\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=151mm,textheight=232mm,headheight=14pt,headsep=7mm,centering]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,mathrsfs,booktabs}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[unicode,bookmarksnumbered,hidelinks,pdfdisplaydoctitle,hyperfootnotes=false]{hyperref}
\hypersetup{pdftitle={Dimensions of spaces of finite multiple zeta values},
  pdfauthor={Junrong Luo},pdfsubject={Number theory}}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=*}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title{\LARGE Dimensions of spaces of finite multiple zeta values}
\author{Junrong Luo}
\date{}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\bk}{\mathbf k}
\newcommand{\bu}{\mathbf u}
\newcommand{\bb}{\mathbf b}
\newcommand{\dens}{\overline{\delta}_{\mathbb P}}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\dep}{dep}
\DeclareMathOperator{\supp}{supp}
\begin{document}
\maketitle
{\renewcommand{\thefootnote}{}\footnotetext{%
}}
\begin{abstract}
We prove that the dimension over the rationals of the space of finite
multiple zeta values of weight $w$ is bounded below by a constant times
$2^{w/3}/(w(\log(2w))^{4/3})$ for every sufficiently large $w$.
The same bound holds after restriction to any set of primes of positive
upper relative density and passage to the quotient by sequences supported
on a set of relative density zero. At each fixed depth at least five
the dimensions are unbounded as the weight varies. We also obtain
uniform estimates for growing depths and, along subsequences, exponential
lower bounds for any prescribed limiting depth-to-weight ratio in
$(0,1)$, with bounded entries and bounded runs of ones. The proof
compares the ranks of matrices of
coefficients of finite multiple polylogarithms with ranks obtained from
iterated integrals in characteristic zero. We use nonvanishing estimates
for Bernoulli numbers to pass from a range of weights to a single weight.
\end{abstract}
{\small\linespread{0.94}\selectfont\tableofcontents}
\clearpage

\section{Introduction}

Zagier's dimension conjecture \cite[\S9]{Zagier} predicts that the
dimension over $\Q$ of the space of classical multiple zeta values
of weight $w$ is $d_w$, where
\[
 d_0=1,\qquad d_j=0\quad(j<0),\qquad
 d_j=d_{j-2}+d_{j-3}\quad(j>0).
\]
The upper bound follows from the work of Terasoma \cite{Terasoma}
and Deligne and Goncharov \cite[Corollaire~5.25]{DeligneGoncharov}.
Brown's theorem on the Hoffman basis of motivic multiple zeta values
\cite[Theorem~1.1]{Brown} gives, on taking periods, an explicit
spanning family of this cardinality, indexed by the compositions of
$w$ into twos and threes proposed by Hoffman \cite{Hoffman1997}.
For the finite multiple zeta values of Kaneko and Zagier there is
now a spanning theorem of the same kind. In the ring in which these
values are defined, however, even the nonvanishing of a single value
of positive weight proved elusive. Our main result gives an exponential
lower bound for the dimension in every sufficiently large weight.

\subsection{The dimension in a single weight}
An index $\bk=(k_1,\ldots,k_r)$ is a finite sequence of positive
integers of weight $\wt(\bk)=k_1+\cdots+k_r$ and depth $\dep(\bk)=r$.
Write
\[
 H_N(\bk)=\sum_{N\ge n_1>\cdots>n_r\ge1}
      \frac{1}{n_1^{k_1}\cdots n_r^{k_r}},\qquad
 H_N^\star(\bk)=\sum_{N\ge n_1\ge\cdots\ge n_r\ge1}
      \frac{1}{n_1^{k_1}\cdots n_r^{k_r}} .
\]
The empty index has weight and depth zero and both sums are $1$.
For $k_1\ge2$ the limit of the first sum is the classical multiple
zeta value $\zeta(\bk)$. In the finite setting every index is allowed.
Let $\mathbb P$ be the set of primes and put
\[
 \mathcal A=\left(\prod_{p\in\mathbb P}\F_p\right)\bigg/
                    \left(\bigoplus_{p\in\mathbb P}\F_p\right).
\]
Write $\circ$ for either the absence of a superscript or a star. The
finite multiple zeta value and the finite multiple zeta-star value
are respectively the classes
\[
 \zeta_{\mathcal A}^{\circ}(\bk)=(h_p^\circ(\bk))_p,\qquad
 h_p^\circ(\bk)=H_{p-1}^\circ(\bk)\bmod p .
\]
Let $Z_w^{\mathcal A}$ be the $\Q$-span of the strict values of
weight $w$. Expanding equalities in the star sums gives the same
space at each weight.

Kaneko and Zagier \cite{KZ} conjecture an isomorphism between the
algebra of finite multiple zeta values and the algebra of classical
multiple zeta values modulo the ideal generated by $\zeta(2)$, sending
finite values to symmetric multiple zeta values. See also
\cite{Kaneko2019,Yasuda}. The predicted dimension in weight $w\ge3$
is $d_w-d_{w-2}=d_{w-3}$. Zhao's conjectural basis
\cite[Conjecture~8.1(ii), arXiv version]{Zhao2016} consists in our
decreasing convention of the indices $(1,2,\bu)$, where $\bu$ runs
over the compositions of $w-3$ into twos and threes, including the
empty composition at $w=3$. Seki \cite[Theorem~A]{SekiBasis} proved
that these Zhao indices span $Z_w^{\mathcal A}$. A different family
of the same size is given in \cite{BachmannHoffman}. Thus the predicted
upper bound is available in the finite case too.

To describe the lower bounds known in small weight, write $B_n$ for
the Bernoulli numbers with $B_1=-1/2$. For odd $j\ge3$ the finite zeta
value $Z_{\mathcal A}(j)$ of Kaneko and Zagier is
\[
 z_j=(z_{j,p})_p,\qquad z_{j,p}=B_{p-j}/j\bmod p\quad(p>j).
\]
We disregard finitely many exceptional primes in such definitions.
The depth-one value $\zeta_{\mathcal A}(j)$ vanishes, whereas
$\zeta_{\mathcal A}(j-1,1)=jz_j$ by the depth-two formula
\cite{Hoffman,Zhao2008}. Matsusaka \cite[Theorem~1.1]{Matsusaka}
answered a question of Seki \cite[Problem~1]{Seki} by proving that
at least one of $z_3,z_5$ is nonzero. Bachmann \cite{Bachmann} proved
$z_3\ne0$, and Ogarko \cite[Theorem~1]{Ogarko} showed that the lower
relative density of the primes with $z_{3,p}\ne0$ exceeds $0.2946$.
In \cite[Theorems~1.1 and~1.2]{Luo2026} the author proved that $1,z_3,z_5$
are linearly independent and obtained a lower bound of order
$(J/\log J)^{1/2}$ for the dimension spanned by $1$ and the odd
$z_j$ through weight $J$. The latter question, like the classical
problem of linear independence of odd zeta values
\cite{Rivoal2000,BallRivoal,Fischler}, allows the weight to vary.
At any one odd weight the depth-two formula supplies at most one
dimension.

We shall work with a quotient which keeps track of the size of the
support of a sequence. For $S\subseteq\mathbb P$ write
\[
 \dens(S)=\limsup_{x\to\infty}\frac{\#\{p\le x:p\in S\}}{\pi(x)}
\]
for its upper relative natural density among the primes. Throughout,
$E$ is a set of primes with $\eta=\dens(E)>0$. Put
\[
 \mathcal D_E=\left(\prod_{p\in E}\F_p\right)\bigg/
    \{x:\dens(\supp x)=0\},\qquad \supp x=\{p\in E:x_p\ne0\}.
\]
Finite subadditivity makes the denominator an ideal. Both rings are
$\Q$-algebras by reduction of rationals outside finitely many primes.
Let $Z_w^{\mathcal D}(E)$ be the image of $Z_w^{\mathcal A}$ under
the natural restriction $\mathcal A\to\mathcal D_E$, and write
\[
 D_E(J)=\dim_{\Q}\sum_{j=0}^J Z_j^{\mathcal D}(E),\qquad
 Z_0^{\mathcal D}(E)=\Q .
\]
Here the sum is taken inside $\mathcal D_E$. All dimensions below are
over $\Q$, and $\log$ denotes the natural logarithm.

\begin{theorem}\label{thm:weight}
For every set $E$ of primes of positive upper relative density,
\[
 D_E(J)\gg_E\frac{2^{J/3}}{(\log(2J))^{4/3}} .
\]
For every sufficiently large $w$ one has
\[
 \dim Z_w^{\mathcal A}\ge\dim Z_w^{\mathcal D}(E)
      \gg_E\frac{2^{w/3}}{w(\log(2w))^{4/3}} .
\]
\end{theorem}

In particular the lower limit of $(\dim Z_w^{\mathcal A})^{1/w}$
is at least $2^{1/3}=1.25992\ldots$. The number predicted by the
dimension conjecture is the real solution greater than one of
$x^3=x+1$, namely $1.32471\ldots$.

\subsection{Depth and the entries of an index}
Let $Z^\circ_{w,r}(E)$ denote the span in $\mathcal D_E$ of the
values of weight $w$ and depth exactly $r$ in the indicated convention.
We use the actual number of entries as depth. Put
$F_R Z_w(E)=\sum_{0\le r\le R}Z_{w,r}(E)$ for the depth filtration
and $D_E(J,R)=\dim\sum_{v=0}^J F_R Z_v(E)$. Identities among values
of prescribed weight and depth include the sum formula of Saito and
Wakabayashi \cite{SaitoWakabayashi}. Our next result concerns the
dimension of the span itself, before passing to any quotient by
smaller depths.

\begin{theorem}\label{thm:fixed}
Let $g\ge2$ and $r>3(g+1)/2$ be integers. Then
\[
 D_E(J,r)\gg_{g,E}\frac{J^{(g+1)/2}}{\sqrt{\log(2J)}},\qquad
 \dim Z_{v,r}(E)\gg_{g,r,E}\frac{v^{(g-1)/2}}{\sqrt{\log(2v)}}
                 \quad\text{for infinitely many $v$}.
\]
For every integer $a\ge2$ one has
\[
 D_E(J,3a)\gg_{a,E}\frac{J^a}{\log(2J)},\qquad
 \dim Z_{v,3a}(E)\gg_{a,E}\frac{v^{a-1}}{\log(2v)}
                 \quad\text{for infinitely many $v$}.
\]
\end{theorem}

Taking $g=2$ gives a lower bound $\gg_{r,E}\sqrt{v/\log(2v)}$ along
an infinite sequence at every fixed depth $r\ge5$. At depth six we
obtain $\gg_E v/\log(2v)$. When the depth grows at least logarithmically
we can prescribe both weight and depth throughout an interval.

\begin{theorem}\label{thm:growing}
There exist absolute constants $C,c,c'>0$ such that, for every
sufficiently large $w$ depending on $E$ and every integer
$C\log(2w)\le r\le cw$, in either convention,
\[
 \dim Z^\circ_{w,r}(E)\ge\exp\big(c'r\log(ew/r)\big),\qquad
 \log\dim Z^\circ_{w,r}(E)\asymp r\log(ew/r).
\]
If $r/\log(2w)\to\infty$ and $r/w\to0$, then
\[
 \log\dim Z^\circ_{w,r}(E)\ge(1/3-o(1))r\log(w/r).
\]
For star sums the same estimates hold for $Z^\star_{w,w+1-r}(E)$
with the same right hand sides.
\end{theorem}

For $0<\rho<1$ put
$h(\rho)=-\rho\log_2\rho-(1-\rho)\log_2(1-\rho)$.
At depth $\rho v+O(1)$ the total number of indices of weight $v$ is
$2^{h(\rho)v+o(v)}$. Let $U^\circ_{v,r}(A;E)$ be the subspace of
$Z^\circ_{v,r}(E)$ spanned by indices with every entry at most $A$
and with at most $A$ consecutive entries equal to one.

\begin{theorem}\label{thm:alphabet}
Fix $0<\rho<1$, $0<\epsilon<h(\rho)/3$ and integers $m_0\ge1,a_0$.
There exists an integer $A\ge1$ depending only on $\rho,\epsilon,m_0$
such that for every $E$ and either convention there is an integer
$a$ for which infinitely many $v\equiv a_0\pmod{m_0}$ satisfy
\[
 \dim U^\circ_{v,\lfloor\rho v\rfloor+a}(A;E)
             \ge 2^{(h(\rho)/3-\epsilon)v}.
\]
More precisely, for every $\eta_0>0$ there is a finite set of integers
$\mathcal I$, depending only on $\rho,\epsilon,m_0,\eta_0$, such that
if $\dens(E)\ge\eta_0$, then for every sufficiently large $W$ there are
$v\equiv a_0\pmod{m_0}$ in $[(1/3-\epsilon)W,W]$ and $a\in\mathcal I$
for which the same dimension is at least $2^{(h(\rho)/3-\epsilon)W}$.
\end{theorem}

\subsection{Products}
The stuffle product gives $Z_i^{\mathcal D}(E)Z_j^{\mathcal D}(E)
\subseteq Z_{i+j}^{\mathcal D}(E)$. To keep track of the weight, take
the externally graded algebra
\[
 R(E)=\bigoplus_{w\ge0} Z_w^{\mathcal D}(E)T^w\subseteq\mathcal D_E[T].
\]
We abbreviate $Z_w^{\mathcal D}(E)$ to $Z_w$ when $E$ is understood.
For $w\ge1$, put $P_w=\sum_{i=1}^{w-1}Z_iZ_{w-i}$, so that
$q_w(E)=\dim(Z_w/P_w)$ is the dimension in weight $w$ of the space of
indecomposables $R(E)_+/R(E)_+^2$.

For each target weight $w$, let $V_w T^w$ be the degree-$w$ part
of the subalgebra generated by the individual values of positive
weight $j$, multiplied by $T^j$, in either convention, whose depth
$r$ satisfies
\[
 r\le0.74\log(2w)\qquad\text{or}\qquad j-r\le0.74\log(2w).
\]
Let $\mathcal B_w$ be the span of monomials of total weight $w$
in the $z_j$ for odd $j\ge3$, allowing a single factor. Let $L_w$
be the span in both conventions of the weight-$w$ values of depth
$r\le w/25$ or $r\ge24w/25$.

\begin{corollary}\label{cor:products}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item One has $\limsup_{w\to\infty}q_w(E)^{1/w}\ge2^{1/3}$.
For every sufficiently large $w$,
\[
 \dim\bigl(Z_w/(V_w+L_w)\bigr)
       \gg_E \frac{2^{w/3}}{w(\log(2w))^{4/3}} .
\]
In particular this holds modulo $V_w$ and modulo $\mathcal B_w+L_w$.
The bounds of Theorem~\ref{thm:alphabet} also hold for the images of
the indicated spaces modulo $\mathcal B_v$.
\item With Seki's spanning theorem for Zhao indices, one obtains,
for $t=2^{-1/3}$,
\[
 \sum_{j=1}^J q_j(E)t^j\ge
       \log J-\tfrac43\log\log(2J)-O_E(1),\qquad
 \limsup_{j\to\infty} j q_j(E)t^j\ge1 .
\]
For each sufficiently large $w$ there is an integer $k$ with
$0.372(w-3)<k<0.454(w-3)$ such that the Zhao indices of depth $k+2$
span a space of dimension
\[
 \gg_E \frac{2^{w/3}}{w^2(\log(2w))^{4/3}}
               \quad\text{in } Z_w/(\mathcal B_w+L_w).
\]
For infinitely many $w$ there is a $k$ in the same interval giving
dimension $\gg_E 2^{w/3}/w^2$ in $Z_w/P_w$.
\end{enumerate}
\end{corollary}

\subsection{Outline of the proof}
The initial difficulty is that, at any fixed prime $p$, all the
harmonic sums $h_p^\circ(\bk)$ lie in the one-dimensional space
$\F_p$ over itself. We use instead
a matrix of correlations of finite multiple polylogarithms. Its rows
and columns are indexed by binary words and integer translates. At
$p$ the matrix factors through the $p$ possible positions of a
summation variable. Its initial conditions are finite multiple zeta
values. Over $\Q$ the corresponding differential system has solutions
in iterated integrals, and evaluation along a suitable plane path gives
a negative definite matrix. A bound for the order of vanishing of
polynomial combinations of the solutions then gives a lower bound
for the rank modulo auxiliary rows. These rows account both for a
basis of the values through weight $J$ and for the coefficients of
the undetermined parameters of higher weight. The latter involve only
integrals of length at most $2\ell-J-1$ when the words have length
at most $\ell$. Balancing their number against $2^{\ell/2}$ accounts
for the exponent $1/3$. A single nonzero integer minor measures the
loss of rank at all the primes under consideration.

To move a space from one weight to another we multiply by monomials
in the $z_j$. Zero divisors make it necessary to control where these
monomials vanish. We use matrices of translates of rational functions
in one and two variables to obtain sets of odd weights with a nonzero
coordinate at a large proportion of the primes. A finite covering of
the required set of primes then permits a rational linear combination
of monomials to act injectively on the space in question.

For strict sums the correlations come from multiplication modulo
$z^p-1$. For star sums we take a single coefficient in an ordinary
polynomial product. This second construction allows us to count the
letters complementary to depth and apply Hoffman duality. A symmetric
polynomial identity expresses suitable values in terms of values of
prescribed depth at the same weight. For bounded entries a different
restriction, on the number of each letter in every suffix of a word,
controls the dimension at a prescribed proportion of the weight.

Section~\ref{sec:sums} gives the identities and the two differential
systems. Section~\ref{sec:rank} proves the cumulative dimension bound.
We establish the nonvanishing estimates in Section~\ref{sec:support}
and deduce the fixed-weight and product results in
Section~\ref{sec:weights}. Sections~\ref{sec:depth} and
\ref{sec:alphabet} treat depth and finite alphabets, respectively.
\section{Harmonic sums and finite multiple polylogarithms}\label{sec:sums}

\subsection{Identities at fixed weight}
We use the Bernoulli polynomials defined by
\[
 \frac{te^{xt}}{e^t-1}=\sum_{n\ge0} B_n(x)\frac{t^n}{n!},
 \qquad B_n=B_n(0).
\]
Thus $B_1=-1/2$, and $B_n$ is $p$-integral for $0\le n\le p-2$, as is
seen by inverting $(e^t-1)/t$ through degree $p-2$. For an index
$\bk=(k_1,\ldots,k_r)$ let $\overleftarrow{\bk}=(k_r,\ldots,k_1)$.
The change of variables $n\mapsto p-n$ gives the reversal formula
\[
 \zeta_{\mathcal A}^{\circ}(\bk)
   =(-1)^{\wt(\bk)}\zeta_{\mathcal A}^{\circ}(\overleftarrow{\bk})
\]
in either convention \cite[Theorem~4.5]{Hoffman}. We shall use the
depth-two evaluation of Zhao and Hoffman
\cite[Theorem~3.1, arXiv version]{Zhao2008}, \cite[Theorem~6.1]{Hoffman}.
In our convention, for $a,b\ge1$ and $j=a+b$, it reads
\begin{equation}\label{eq:double}
 \zeta_{\mathcal A}(a,b)=\zeta_{\mathcal A}^{\star}(a,b)
 =\begin{cases}(-1)^a\binom ja z_j&\text{if $j$ is odd},\\
 0&\text{if $j$ is even}.\end{cases}
\end{equation}
Indeed, $\sum_{n=1}^{p-1}n^{-j}=0$ in $\F_p$ for $p>j+1$, which accounts
for the equality of the two sums. In the strict sum replace the inner
sum by
\[
 \sum_{m<n}m^{p-1-b}=\frac{B_{p-b}(n)-B_{p-b}}{p-b}.
\]
After multiplication by $n^{-a}$ only the constant power of $n$ contributes
to the sum over $\F_p^\times$. This gives
$b^{-1}\binom{p-b}{a}B_{p-j}=(-1)^a j^{-1}\binom ja B_{p-j}$ in $\F_p$.
The Bernoulli number vanishes when $p-j>1$ is odd.

For the stuffle product of two strict sums one compares their largest
summation variables. Either one precedes the other, or the two are equal
and their exponents are added. Iterating gives the sum over all
interleavings with these possible mergers, counted with multiplicity
\cite{IKZ,KZ}. For star sums the sign of each merger is negative.
Indeed the two weak inequalities between the largest variables count
equality twice, so one subtracts the term with equal variables before
continuing with the remaining sums. In both cases the weights add, and
the resulting depths lie between the larger of the two depths and their
sum. Expanding every equality in a star sum gives a sum of strict values
over all ways of merging consecutive entries. Inversion on subsets of
the $r-1$ separators gives the converse, whence
\begin{equation}\label{eq:filtration}
 F_r Z_w(E):=\sum_{s\le r}Z_{w,s}(E)=\sum_{s\le r}Z^\star_{w,s}(E).
\end{equation}

For a nonempty index $\bk$ of weight $w$, its Hoffman dual $\bk^\vee$
has as its proper partial sums the complement of those of $\bk$ in
$\{1,\ldots,w-1\}$. We recall the proof of the duality
\cite[Theorem~4.6]{Hoffman}
\begin{equation}\label{eq:dual}
 \zeta_{\mathcal A}^\star(\bk^\vee)=-\zeta_{\mathcal A}^\star(\bk),
 \qquad \dep(\bk^\vee)=w+1-\dep(\bk).
\end{equation}
Denote by $D_{\bk}(N)$ the sum defining $H_N^\star(\bk)$ with the
additional factor $(-1)^{n_1-1}\binom N{n_1}$. Then
$D_{(1)}(N)=H_N(1)$ by taking first differences in $N$. Increasing
$k_1$ by one replaces $D_{\bk}(N)$ by $\sum_{t=1}^N D_{\bk}(t)/t$,
since $\sum_{t=b}^N\binom tb/t=\binom Nb/b$. Placing a $1$ before $\bk$
replaces it by $\sum_{t=1}^N(D_{\bk}(t)-D_{\bk}(t-1))/t$. In fact the
first difference of $D_{(1,\bk)}$ is
\[
 \frac1N\sum_{a=1}^N(-1)^{a-1}\binom Na H_a^\star(\bk)
 =\frac{D_{\bk}(N)-D_{\bk}(N-1)}{N},
\]
by summing the alternating binomial coefficients from $a=n_1$ to $N$.
On taking the dual, the two operations on indices are interchanged.
The two recursions therefore give $D_{\bk}(N)=H_N^\star(\bk^\vee)$.
Taking $N=p-1$ proves \eqref{eq:dual}.

The following identity will allow us to prescribe the depth without
changing the weight. It applies before restriction to a set of primes.

\begin{lemma}\label{lem:insert}
Let $\bk$ have weight $w$ and depth $d<r$. If some $k_i\ge r$, then
$\zeta_{\mathcal A}^\circ(\bk)$ is a rational linear combination of
values of weight $w$ and depth exactly $r$ in the same convention.
\end{lemma}

\begin{proof}
Put $h=r-d$. For $h$ positive integers $u_1,\ldots,u_h$ define
\[
 C_{\bu}(X_1,\ldots,X_d)=[t_1\cdots t_h]\prod_{i=1}^d
            \left(1-\sum_{\nu=1}^h t_\nu X_i^{u_\nu}\right)^{-1}.
\]
Fix a summation chain and put $X_i=n_i^{-1}$. For any index $\bb$
of length $d$ and weight $w-\sum u_\nu$, sum $X_1^{b_1}\cdots X_d^{b_d}
C_{\bu}$ over the chains. The result is the sum obtained by inserting
the $u_\nu$ in all possible orders and positions in $\bb$, multiplied
by $(-1)^h$ in the strict case and by $1$ in the star case. Equal
entries are distinguished by their subscripts.

To see this, take $p>w+1$ and write $U(x)=\sum_\nu t_\nu x^{u_\nu}$.
In the product of $1+U(n^{-1})$ over $\F_p^\times$ every coefficient
of positive weight at most $w$ vanishes by scaling $n$ by a generator
of $\F_p^\times$. The same holds for the product of $(1-U(n^{-1}))^{-1}$.
For strict insertions one deletes the occupied sites from the first
product by dividing by their factors. The required coefficient is
$(-1)^h C_{\bu}$. For star insertions a site occupied $b$ times has
$b+1$ gaps into which ordered strings may be inserted. Its factor is
$(1-U(n^{-1}))^{-b-1}$. Removing the full product leaves $b$ reciprocal
factors at this site, giving $C_{\bu}$.

Let $h_j$ and $p_j$ be the complete symmetric polynomial and the power
sum in the $X_i$. Extracting coefficients and then taking the logarithmic
derivative of $\sum h_j t^j=\prod_i(1-tX_i)^{-1}$ gives
\[
 \frac{C_{(1^{h-1},a+1)}}{(h-1)!}
  =\sum_{s=a+1}^{a+h}p_s h_{a+h-s}
  =(a+h)h_{a+h}-\sum_{s=1}^a p_s h_{a+h-s}.
\]
Here $1^{h-1}$ denotes $h-1$ entries equal to $1$. It follows successively
for $0\le a<d$ that the homogeneous ideal generated over $\Q$ by these
$d$ polynomials contains $h_h,\ldots,h_{h+d-1}$. Multiplying the generating
series by $\prod_{j\ne i}(1-tX_j)$ and taking degree $r-1$ shows that it
also contains $X_i^{r-1}$. Factor this power out of $X^\bk$ and express it
in the ideal using homogeneous coefficients. Each remaining monomial has
positive exponents since $k_i\ge r$. Applying the insertion formula to
each term proves the assertion.
\end{proof}

\subsection{Two matrices of coefficients}\label{sub:systems}
Encode an index by the binary word
$X^{k_1-1}Y\cdots X^{k_r-1}Y$. We use the same letter $i$ for an
index and its word, write $|i|$ for its weight, and put
$c(i)=\#X(i)=|i|-\dep(i)$. Let $\mathscr W$ be a finite suffix-closed
set of such words containing the empty word $e$ and $Y$. Set
$n=\#\mathscr W$ and $\ell=\max |i|$. On the space with basis
$e_i$, $i\in\mathscr W\setminus\{e\}$, let $P_X,P_Y$ be the operators
of left concatenation, with result zero outside the set. Put $u=e_Y$,
and write
\[
 \partial=z(1-z)\frac{d}{dz},\qquad
 \mathscr L_A(M)=AM+MA^t.
\]
We take the following components of finite multiple polylogarithms
\cite[Definition~1.2]{SakugawaSeki}, with $i'=(i_2,\ldots,i_r)$,
\[
 L_{p,i}(z)=\sum_{t=1}^{p-1}\frac{H_{t-1}(i')}{t^{i_1}}z^t,\qquad
 L^\star_{p,i}(z)=\sum_{t=1}^{p-1}\frac{H^\star_t(i')}{t^{i_1}}z^t,
 \qquad L^\circ_{p,e}=1 .
\]
All coefficients here lie in $\F_p$. For nonempty $i,j$, with
$j=(j_1,\ldots,j_s)$, the initial conditions in the two constructions
will involve
\begin{equation}\label{eq:data}
 h_i=h_p^\circ(i),\qquad
 C_{ij}=(-1)^{|j|}h_p^\circ(j_s,\ldots,j_2,j_1+i_1,i_2,\ldots,i_r).
\end{equation}
In particular $C_{ij}$ has weight $|i|+|j|$ and depth
$\dep(i)+\dep(j)-1$. Put $\gamma=u+P_Y h$ with $h=(h_i)_{i\ne e}$.

In characteristic zero regard $h,C$ as arbitrary constants. In the strict
case put $P=(1-z)P_X+zP_Y$, $g(z)=\gamma-zu$, and define $f,M$ by
\begin{equation}\label{eq:strict}
 \begin{aligned}
 \partial f&=P f+zu,& f(0)&=0,\\
 \partial M&=\mathscr L_P(M)-g f^t-fg^t-\mathscr L_{P_X}(C),
    & M(0)&=C.
 \end{aligned}
\end{equation}
For the star case put $P=-(1-z)P_X+zP_Y$ and use instead
\begin{equation}\label{eq:star}
 \begin{aligned}
 \partial f&=P f-z\gamma,& f(0)&=0,\\
 \partial M&=\mathscr L_P(M)+u f^t+f u^t+\mathscr L_{P_X}(C),
     &M(0)&=C .
 \end{aligned}
\end{equation}
Write $W=\left(\begin{smallmatrix}M&f\\ f^t&0\end{smallmatrix}\right)$
in the star case. Both systems determine unique power series, affine
in $h,C$. Indeed at positive degree $b$ one solves first for $f_b$ and
then for $M_b$ by subtracting a nilpotent operator from $b$ times the
identity. In \eqref{eq:strict} the vector $f$ is independent of the
parameters. Over $\F_p$ the same argument applies through degree $p-1$.

\begin{lemma}\label{lem:prime}
With the specialisation \eqref{eq:data}, let $L$ denote the column of
nonempty $L_{p,i}$ in the strict case and the column of all $L^\star_{p,i}$
with $e$ last in the star case. For $0\le s<p$ one has
\begin{align}
 [z^s]M&=[z^s](LL^t\bmod (z^p-1)) &&\text{in the strict case},\label{eq:cyc}\\
 [z^s]W&=[z^{p-s}]LL^t &&\text{in the star case}.\label{eq:ord}
\end{align}
For $0\le a<m$, $1\le b\le B$ and $m+B<p$, the rectangular block
Hankel matrix formed from either right hand side at $s=a+b$ has rank
at most $p$ over $\F_p$.
\end{lemma}

\begin{proof}
At $s=0$ the two outer variables for nonempty indices sum to $p$.
Reflecting the entire second chain replaces its first variable by the
first variable of the other chain, and gives exactly \eqref{eq:data}.
In \eqref{eq:ord} a factor indexed by $e$ makes the degree-$p$
coefficient zero.

For strict inequalities, taking differences of successive partial sums
gives $\partial L=P L+zu-z^p\gamma$. The operator $\partial$ descends
to $\F_p[z]/(z^p-1)$. The representative of $L$ of degree less than $p$
agrees with $f$ through degree $p-1$, by the equation before reduction.
In the quotient we have $zu-z^p\gamma=-g(z)$. Hence
\[
 \partial(LL^t)=\mathscr L_P(LL^t)-gL^t-Lg^t .
\]
Reading the coefficients of degrees $1,\ldots,p-1$ gives precisely the
recursion for $M$, since the terms of degree $p$ affect only the
constant coefficient. The constant term of the right hand side of
\eqref{eq:strict} at $z=0$ is zero by the subtraction of
$\mathscr L_{P_X}(C)$. This proves \eqref{eq:cyc}.

For star sums let $L_+$ be the nonempty part of $L$. Differencing at
a leading $1$ now gives the coefficient of the remaining polylogarithm
at the same summation variable. Consequently
\[
 \partial L_+=((1-z)P_X+P_Y)L_++zu-z^p\gamma .
\]
Write $f_s=[z^{p-s}]L_+$ and $M_s=[z^{p-s}]L_+L_+^t$. Taking the
coefficient of $z^{p-s+1}$ in this equation and in the product rule,
for $1\le s<p$, gives
\begin{align*}
 (sI+P_X)f_s&=((s-1)I+P_X+P_Y)f_{s-1}-\mathbf1_{s=1}\gamma,\\
 (sI+\mathscr L_{P_X})M_s
    &=((s-1)I+\mathscr L_{P_X+P_Y})M_{s-1}+u f_s^t+f_su^t .
\end{align*}
Indeed $z^p\gamma L_+^t$ and its transpose have no term of degree at
most $p$. These are the coefficient equations of \eqref{eq:star}.

Finally write $l_i(t)=[z^t]L_i$. In \eqref{eq:cyc} extend these
coefficients periodically, and in \eqref{eq:ord} extend them by zero
outside $[0,p-1]$. The entries in the two cases are respectively
\[
 \sum_{t=0}^{p-1}l_i(t+a)l_j(b-t),\qquad
 \sum_{t=0}^{p-1}l_i(t-a)l_j(p-b-t).
\]
In the second sum every contributing pair occurs since $a\ge0$ and
$b\ge1$. Both expressions factor through a space of dimension $p$.
\end{proof}

\section{Iterated integrals and ranks of coefficient matrices}\label{sec:rank}

\subsection{A path and two negative definite matrices}
Let $I_e=1$, and for words ending in $Y$ take the primitives with
zero constant term specified by
\[
 dI_{Xv}=I_v\,dx,\qquad dI_{Yv}=I_v\,dy,\qquad
 dx=\frac{dz}{z},\quad dy=\frac{dz}{1-z}.
\]
In particular $[z^b]I_i=b^{-i_1}H_{b-1}(i')$ for $b\ge1$ and $i\ne e$.
This follows by induction from the two differential equations.
We shall evaluate these functions on paths in the sense of iterated
integrals \cite{Chen}. We give the algebraic detail which allows us
to use such evaluations on determinants.

Let $J_v$ be the analogous integrals based at $1/2$, now for all binary
words, with $J_e=1$. They are linearly independent over $\C(z)$. In
a relation of least possible maximal length choose the number of terms
of that length minimal and normalise one of their coefficients to $1$.
Differentiation removes this term, so every coefficient in the resulting
relation vanishes. In particular the coefficients of maximal length are
constants. At a word $v$ one letter shorter we obtain
\[
 r'_v+\frac{c_{Xv}}z+\frac{c_{Yv}}{1-z}=0 .
\]
A rational derivative has zero residues at $0$ and $1$, forcing both
constants to vanish. This proves independence, the case of length zero
being immediate. The change of base point
$I_v=\sum_{v=ab}J_a I_b(1/2)$ follows by differentiation and evaluation
at $1/2$. It is triangular in length, so the $I_v$ are independent as
well. The same proof works on $[2,3]$ for the forms $dt/t,dt/(t-1)$
with base point $2$.

The product of two iterated integrals is the sum over shuffles of the
two words, with multiplicities, by subdivision of the product of their
integration simplices. Words ending in $Y$, together with $e$, are closed
under this operation. Thus assigning to each $I_v$ the corresponding
iterated integral along a fixed smooth plane path defines an algebra
homomorphism on their $\C(z)$-span, fixing $\C(z)$. The first letter
always denotes the outermost integral. Scaling both differentials of the
path by $\lambda$ gives a factor $\lambda^{|v|}$, and scaling $dx$ alone
gives $\lambda^{c(v)}$.

Put $D=P_X\,dx+P_Y\,dy$. Consider along a path the equations
\begin{equation}\label{eq:standard}
 df_0=D f_0+u\,dy,\qquad
 dM_0=D M_0+M_0D^t-(u f_0^t+f_0u^t)\,dx
\end{equation}
with zero initial conditions. These are \eqref{eq:strict} with
$h=C=0$, expressed in differentials. Iteration terminates since every
concatenation increases length.

\begin{lemma}\label{lem:path}
On the path $x'(s)=1/(3-s)$, $y'(s)=1/(2-s)$, $0\le s\le1$,
the real symmetric matrix $M_0(1)$ is negative definite.
\end{lemma}

\begin{proof}
Let $G(s)$ be the transport from $s$ to $1$ for the homogeneous
equation $df=Df$. Thus $G(1)=I$ and
$G'=-G(P_Xx'+P_Yy')$. Set $t=3-s$,
$g(t)=G(3-t)u$ and $b(t)=G(3-t)f_0(3-t)$. Then $b(3)=0$ and
$b'(t)=-g(t)/(t-1)$. Differentiating $G M_0G^t$ gives
\begin{align}
 M_0(1)&=-\int_2^3(gb^t+bg^t)\,\frac{dt}{t}
 =\int_2^3 \frac{t-1}{t}(bb^t)'\,dt \notag\\
 &=-\frac12 b(2)b(2)^t-\int_2^3 b(t)b(t)^t\,\frac{dt}{t^2}.
 \label{eq:negative}
\end{align}
The component of $g(t)$ at $vY$ is the iterated integral for the word
$v$ read backwards, in the forms $dt/t,dt/(t-1)$ from $2$ to $t$.
Indeed the equation for $G(3-t)$ acts by multiplication on the right,
and every intervening suffix of $vY$ belongs to $\mathscr W$. These
components, including the constant $1$, are independent by the residue
argument above. Differentiating a relation among the components of $b$
therefore proves their independence. The last integral in
\eqref{eq:negative} is positive definite.
\end{proof}

\begin{lemma}\label{lem:starnegative}
Let $\Delta_{ii}=(-1)^{c(i)}$ on nonempty words. At $h=C=0$ the
solution of \eqref{eq:star} is
\begin{equation}\label{eq:conj}
 f=-\Delta f_0,\qquad M=\Delta(M_0-f_0f_0^t)\Delta .
\end{equation}
The identities hold on paths, and $M(1)$ on the path of
Lemma~\ref{lem:path} is negative definite.
\end{lemma}

\begin{proof}
Conjugation by $\Delta$ changes the sign of $P_X$ and fixes $P_Y$,
and $\Delta u=u$. In $d(f_0f_0^t)$ the terms besides the homogeneous
action of $D$ are $(uf_0^t+f_0u^t)\,dy$. Subtracting gives the
inhomogeneous term $-(uf_0^t+f_0u^t)(dx+dy)$. After conjugation this is
$(uf^t+fu^t)(dx+dy)$, as required in \eqref{eq:star}. Both initial
values are zero. The assertion on definiteness follows from
\eqref{eq:negative}.
\end{proof}

For later use we describe the dependence on the parameters more precisely.
Write $M=C+M'$ in both equations. The part of $dM'$ coming directly
from $C$ is
\begin{equation}\label{eq:initial}
 \mathscr L_{P_Y-P_X}(C)\,dy\quad\text{or}\quad
 \mathscr L_{P_X+P_Y}(C)\,dy,
\end{equation}
respectively. The subsequent operations on this part concatenate $X$
or $Y$ on one of the two sides with the corresponding differential, up
to sign. For the remaining inhomogeneous terms, the vector multiplying
$f^t$ in $dM'$ is $-u\,dx-P_Yh\,(dx+dy)$ in the strict case and
$u\,(dx+dy)$ in the star case, and likewise for the transposed terms. In either system all entries are linear combinations of $I_v$,
and in position $i,j$ the lengths are at most $|i|+|j|$. A term from
$C_{ab}$ has length at most $|i|+|j|-|a|-|b|$. A term from $P_Yh$
uses at least two letters of a resulting index in one integration.
Consequently the terms of length $|i|+|j|$ in $M_{ij}$ are exactly
those of \eqref{eq:standard} or \eqref{eq:conj} with zero parameters.
If all index entries in $\mathscr W$ are at most $L$, a string of
successive $dx$'s can concatenate at most $L-1$ letters on either
side, with at most one further $dx$ in the passage from $f$ to $M'$.
Thus an entry bound of $2L+1$ suffices for all integral words.

\subsection{Rank modulo auxiliary rows}
We isolate a fact about polynomial approximation for a matrix $F$ of
power series. Its use here is that some rows of $F$ can be kept in the
differential equation even when their coefficients are to be eliminated
from the dimension estimate.

\begin{proposition}\label{prop:rank}
Let $F\in\operatorname{Mat}_{a\times b}(\Q[[z]])$ have entries in the
span of the $I_v$ over $\Q$ and satisfy
\begin{equation}\label{eq:system}
 \partial F=A_L F+F A_R+B ,
\end{equation}
where the three matrices are of degree at most one in $z$. For each of
$A_L,A_R$ assume that its values at $0,1$ and its coefficient of $z$
are nilpotent. Distinguish $n_0$ rows and $n_0$ columns of $F$.
Suppose that under an algebra evaluation as above the entries of the
distinguished columns are polynomials in $\lambda$ of degree at most
$D_0>0$. Suppose the coefficient of $\lambda^{D_0}$ vanishes outside
the distinguished rows and is invertible on the distinguished square.

Put $N=a+b$ and let
\[
 \mathcal H=\big([z^{i+j}]F\big)_{0\le i<m,\ 1\le j\le B_m}.
\]
Let $r_*$ be the rank of the rows other than the $mn_0$ distinguished
ones, counting all translates. If $m\ge N$ and $B_m\ge 8Nm/n_0$, then
$\rank_{\Q}\mathcal H\ge r_*+mn_0/2$.
\end{proposition}

\begin{proof}
For a row relation with coefficient rows $q_i$, put
$Q=\sum_{i=0}^{m-1}q_i z^{m-1-i}$. The relation is equivalent to the
existence of a polynomial row $P_0$ of degree less than $m$ for which
\begin{equation}\label{eq:pade}
 QF+P_0=O(z^{m+B_m}).
\end{equation}
Indeed the tested degrees in $QF$ are $m,\ldots,m+B_m-1$ and the
preceding coefficients determine $P_0$. The dimension of the projection
of this solution space onto the distinguished coefficients of $Q$ is
$mn_0-(\rank\mathcal H-r_*)$. We work over $\C$, which preserves all
the ranks of rational matrices.

Set
\[
 \mathcal M=\begin{pmatrix}A_L&B\\0&-A_R\end{pmatrix},\qquad
 Y_*=\binom{F}{I_b},\qquad \nabla R=\partial R+R\mathcal M.
\]
By \eqref{eq:system},
$(\nabla R)Y_*=\partial(RY_*)-(RY_*)A_R$. Hence the order in
\eqref{eq:pade} is preserved under iteration on $R=(Q,P_0)$, while the
degree increases by at most one at a time. Take the $\C(z)$-span
$\mathcal V$ of all these iterates of all solutions. If it is zero the
assertion follows. Otherwise write $r=\dim\mathcal V$. A basis can be
chosen among iterates of orders less than $N$, since equality of two
successive spans implies stability by the Leibniz rule.

We claim that $\mathcal V$ has a constant basis. Divide the exterior
product of the polynomial basis rows by the greatest common divisor of
its coordinates, obtaining a primitive polynomial vector $v$. For a
matrix $A$ let $A^{[r]}$ denote the endomorphism of the $r$th exterior
power obtained by applying $A$ in one position and summing over the
positions. Stability gives
\[
 \partial v+v\mathcal M^{[r]}=\mu v .
\]
Primitivity implies that $\mu$ is a polynomial, and comparison of
degrees shows that $\deg\mu\le1$ if $\mu\ne0$. The three matrices
$\mathcal M(0),\mathcal M(1),[z]\mathcal M$ are nilpotent by block
triangularity. Their induced endomorphisms in exterior degree $r$ are
nilpotent as well, by triangularisation. Since $v$ is nonzero at both
$0$ and $1$, we have $\mu(0)=\mu(1)=0$. Thus $\mu=0$. If $\deg v=d>0$,
the coefficient of degree $d+1$ gives a left eigenvector of
$([z]\mathcal M)^{[r]}$ with eigenvalue $d$, which is impossible.
The Pl\"ucker coordinates are therefore constant. Row reduction on
any nonvanishing minor gives a constant basis matrix $S$ for $\mathcal V$.

Let $s$ be the rank of $Z=SY_*$ over $\C((z))$. Its rank at zero
is also $s$. Indeed $S\mathcal M=T S$ with $T$ affine by a constant
right inverse of $S$, and $T(0)$ is nilpotent by restriction. Thus
$\partial Z=T Z+Z A_R$. The matrix of all minors of order $s$ satisfies
this equation with the induced actions $T^{[s]}$ and $A_R^{[s]}$,
by differentiating determinants. At zero the sum of these commuting
left and right actions is nilpotent. A first nonzero term of positive
degree $j$ would have coefficient an eigenvector with eigenvalue $j$.
This proves the assertion for $s>0$, and it is immediate for $s=0$.

Write the chosen polynomial basis as $U(z)S$. Then $U$ is polynomial
of degree less than $m+N$ and $\det U\ne0$. Complete $s$ columns of $Z$
independent at zero by constant columns to a square matrix invertible
at zero. After left multiplication by $U$ its first $s$ columns vanish
to order at least $m+B_m$. Hence
\begin{equation}\label{eq:order}
 s(m+B_m)\le\operatorname{ord}_0\det U\le r(m+N).
\end{equation}
If $q$ is the rank of $S$ on the distinguished row positions of $F$,
then $q\le s$. In fact the leading coefficient on the selected columns
of $SY_*$ after evaluation has rank $q$, since $D_0>0$. A corresponding
$q$-rowed minor is nonzero after evaluation and hence before evaluation.
Here the shuffle algebra homomorphism applies to identities of power
series, since the $I_v$ converge on $0<z<1$. Now \eqref{eq:order}
gives $q\le 2Nm/B_m\le n_0/4$. Each coefficient row of a polynomial
solution belongs to the constant row space of $S$, by applying a constant
right inverse. The projected solution space thus has dimension at most
$mq$, which proves the proposition.
\end{proof}

\subsection{A determinant over the integers}
We now apply Proposition~\ref{prop:rank} to \eqref{eq:strict} and
\eqref{eq:star}. Let $\eta=\dens(E)>0$. Retain all of $h$ and any
chosen subset of the entries of $C$ in \eqref{eq:data}. Suppose that
their classes belong to a space $V\subset\mathcal D_E$ of dimension
$d$ containing $1$. Let $\mathscr T$ be a suffix-closed set of $t$
words, each of length at most $2\ell$, containing all integral words
occurring in the contributions of the omitted entries of $C$, including
the constant when necessary.
We allow $\mathscr T=\varnothing$ if there are no omissions. Write
$\kappa\ge1$ for a number such that the Taylor coefficients through
order $M_1$ of all the integrals used, including those in $\mathscr T$,
have a common denominator with prime factors at most $M_1$ and logarithm
at most $\kappa M_1+o(M_1)$ as $M_1\to\infty$.

Two choices will be useful. By the length bound following
\eqref{eq:initial} and the choice of $\mathscr T$, we can take
$\kappa=2\ell$ using $\operatorname{lcm}(1,\ldots,M_1)^{2\ell}$ and
the prime number theorem. If all integral words used have length at
most $2\ell$ and all entries of the corresponding indices are at most
$L'$, we can take
\begin{equation}\label{eq:den}
 \kappa=L'\sum_{a=1}^{2\ell}\frac1a .
\end{equation}
In fact in each strictly decreasing chain in a coefficient of $I_v$,
at most $\min(2\ell,\lfloor M_1/q^j\rfloor)$ variables are divisible
by a prime power $q^j$. A common denominator has logarithm at most
\[
 L'\sum_{q^j\le M_1}\min(2\ell,\lfloor M_1/q^j\rfloor)\log q
 =L'\sum_{a=1}^{2\ell}\psi(M_1/a),
 \qquad \psi(x)=\sum_{q^j\le x}\log q ,
\]
which proves \eqref{eq:den}. The absolute values of the unscaled
coefficients are at most $(1+\log(2M_1))^{2\ell}$ by the harmonic sum
formula for $I_v$.

\begin{proposition}\label{prop:dimension}
In the notation above let $n_0\ge\theta n$, where $0<\theta\le1$.
Suppose one of the following conditions holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There are $n_0$ words of length $\ell$ in $\mathscr W$, and
all words in $\mathscr T$ have length less than $2\ell$.
\item In the star case, $g=\max_{i\in\mathscr W}c(i)\ge1$, there are
$n_0$ words with $c(i)=g$, and every $v\in\mathscr T$ satisfies
$|v|\le2\ell$ and $c(v)\le2g$.
\end{enumerate}
Then
\begin{equation}\label{eq:dimension}
 \eta n\ll_\theta \kappa(d+t+3)^2 .
\end{equation}
\end{proposition}

\begin{proof}
Choose a basis $\tau_0=1,\tau_1,\ldots,\tau_{d-1}$ of $V$ and
representatives in the product of the fields. Write the retained
parameters in this basis, putting zero at omitted positions. This gives
rational vectors $h_\lambda$ and matrices $C_\lambda$. At all primes
of $E$ outside a set of upper relative density zero, all these expansions
hold simultaneously after reduction, since the list is finite. In this
proof all the rational data and the sets of words are fixed as the
number of translates increases.

Write $\gamma_\lambda=\mathbf1_{\lambda=0}u+P_Yh_\lambda$ and
$g_\lambda(z)=\gamma_\lambda-\mathbf1_{\lambda=0}zu$.
In the strict case form the block column $F$ with the following rows,
where $\varepsilon_\lambda$ denotes a coordinate vector of length $d$,
\[
 [\,M_\lambda\mid f\varepsilon_\lambda^t\,]\quad(0\le\lambda<d),
 \qquad [\,f^t\mid0\,],\qquad
 [\,I_v e_j^t\mid0\,]\quad(v\in\mathscr T,\ j\ne e).
\]
Here $M_\lambda$ solves the second equation of \eqref{eq:strict}
with $g_\lambda,C_\lambda$ in place of $g,C$ and the same $f$ throughout. Thus the
first matrix is the constant term of the affine family, the others its
coefficient matrices. To verify \eqref{eq:system}, take
\[
 A_R=\begin{pmatrix}P^t&0\\-G&0\end{pmatrix},\qquad
 G=(g_\lambda(z)^t)_{0\le\lambda<d}.
\]
On the $\lambda$th block the left action is $P$ times this block minus
$g_\lambda(z)[\,f^t\mid0\,]$. The inhomogeneous term is
$[\,-\mathscr L_{P_X}(C_\lambda)\mid zu\varepsilon_\lambda^t\,]$.
On $[\,f^t\mid0\,]$ only the right action and the term $[\,zu^t\mid0\,]$
are needed.

For star sums use the block column of the $d$ matrices $W_\lambda$
given by \eqref{eq:star} with $\gamma_\lambda,C_\lambda$, followed
by $I_v e_j^t$ for $v\in\mathscr T$ and all $j$, including $e$.
On each $W_\lambda$ the left action and the common right action are
$D$ and $D^t$, respectively, with
\[
 D=\begin{pmatrix}P&u\\0&0\end{pmatrix},\qquad
 \partial W_\lambda=D W_\lambda+W_\lambda D^t+
 \begin{pmatrix}
 \mathscr L_{P_X}(C_\lambda)&-z\gamma_\lambda\\
 -z\gamma_\lambda^t&0
 \end{pmatrix}.
\]
In either construction the left action on the auxiliary rows for $v$
uses the suffix obtained by deleting its first letter, with coefficient
$1-z$ or $z$ according as that letter is $X$ or $Y$, and no such term
for $e$. From this action subtract right multiplication of the row by
$A_R$, a combination of rows for the same $v$. In the strict case the
last $d$ entries remain zero. This gives \eqref{eq:system} on every
row. Ordering the auxiliary rows by increasing $|v|$ and then decreasing
$|j|$ makes these left actions strictly triangular. The other left
actions are triangular in increasing length, placing $[\,f^t\mid0\,]$
first in the strict case. The diagonal blocks on the right are nilpotent
at $0$, at $1$ and in degree one. This verifies the nilpotence hypotheses.

Distinguish in the block $\lambda=0$ the indicated $n_0$ rows and
use the same nonempty words for the columns. In case (i), scale both
path differentials. By \eqref{eq:initial} and the length bounds following
it, the degree-$2\ell$ coefficient occurs only on the distinguished rows.
On the selected square it is a principal submatrix of the negative
definite matrix in Lemma~\ref{lem:path} or Lemma~\ref{lem:starnegative}.

In case (ii) scale only $dx$. A term from $C$ in position $i,j$ uses
at most $c(i)+c(j)$ occurrences of $dx$, by \eqref{eq:initial}. A term
from $f$ uses at most one additional $dx$. All $h_i$ with $c(i)=0$
vanish by \eqref{eq:dual} and the depth-one power sum, so their rational
coordinates are zero. Every remaining term of $P_Yh$ uses at least one
$X$ without a corresponding $dx$. Accordingly degree $2g+1$ comes
only from $u$ in $\gamma_0$ and from the $dx$ term in passing from
$f$ to $M$. In \eqref{eq:conj} the product $f_0 f_0^t$ has degree at
most $2g$, while each entry of $M_0$ has precisely $c(i)+c(j)+1$
differentials $dx$ in every term of \eqref{eq:standard}. The required
coefficient is therefore the indicated principal submatrix of
$\Delta M_0(1)\Delta$, again invertible. This also explains the use of
the evaluation on the integrals based at zero when only one differential
is scaled.

Set $K=d+t+3$. The sum $N$ of the numbers of rows and columns of $F$
is at most $Kn$. Take
\[
 B_m=\lceil 16Km/\theta\rceil,\qquad m=\lceil 32x/(\theta n)\rceil,
 \qquad M_1=m+B_m.
\]
For large $x$, Proposition~\ref{prop:rank} gives a nonzero minor of order
$R=r_*+\lfloor\theta nm/2\rfloor$ in $\mathcal H$. At a prime
$M_1<p\le x$ where the expansions in the basis hold, add to each
distinguished row the corresponding rows in the blocks $\lambda>0$
with coefficients $\tau_{\lambda,p}$. Add the contributions of the
omitted entries by means of the rows for $\mathscr T$ at the same
translate. On the distinguished rows and the original columns, these
operations recover the corresponding submatrix of the matrix in
Lemma~\ref{lem:prime}. In the strict case, at any one column translate
the $d$ additional columns on the altered rows are proportional, with
common factors $\tau_{\lambda,p}$ independent of the row. They contribute
at most $B_m$ to the rank. All other rows have rank at most $r_*$ after
reduction, by the vanishing of their larger minors over $\Q$. The whole
matrix thus has rank at most $r_*+p+B_m$.

We may suppose $K\le\theta^2 n/1024$, since otherwise
\eqref{eq:dimension} holds immediately. Then $R-(r_*+p+B_m)\ge
\theta nm/4$ for large $x$. Multiply all entries by the common
denominator and a fixed integer clearing the rational coefficients
in their integral expansions. Discard the finitely many prime divisors
of this integer. The resulting nonzero integer determinant $\mathfrak d$
satisfies
\[
 \log|\mathfrak d|\le Knm\,\kappa M_1+o(m^2),\qquad
 v_p(\mathfrak d)\ge\theta nm/4 .
\]
Indeed $R\le Knm$, and the determinant expansion and the sizes of the
uncleared coefficients contribute $O_{\rm fixed}(m\log(2m))$ to the
logarithm. For the valuation, lift row elimination modulo $p$ to row
operations with determinant in $\Z_{(p)}^\times$. At least
$\theta nm/4$ rows of the chosen square are then divisible by $p$.

For every set of primes $S$ one has
\begin{equation}\label{eq:primeweight}
 \dens(S)=\limsup_{x\to\infty}\frac1x
                  \sum_{\substack{p\le x\\p\in S}}\log p .
\end{equation}
In fact the error on replacing $\log p$ by $\log x$ is bounded by
$\pi(x)\log x-\sum_{p\le x}\log p=o(x)$ by the prime number theorem.
Sum the valuation bounds, allowing $M_1+o(M_1)$ for primes up to $M_1$
and $o(x)$ for the other exceptions. Since $M_1/x\ll_\theta K/n$
in the limit, we obtain \eqref{eq:dimension}.
\end{proof}

\begin{proof}[Proof of the cumulative bound in Theorem~\ref{thm:weight}]
Use the strict system. Fix $\ell\le J<2\ell$, let
$L=\lceil\log_2(4\ell)\rceil$ and take all words through length $\ell$
ending in $Y$ with no run of $L$ letters $X$, together with $e$.
At length $j$ at most a proportion $j2^{-L}$ is excluded, by summing
over possible starting positions. Hence $n\ge 3\cdot2^\ell/4$ and
at least $3n/8$ words have length $\ell$. Retain the parameters of
weight at most $J$, so $d=D_E(J)$ is available. By \eqref{eq:initial}
a contribution from an omitted entry uses at most $k=2\ell-J-1$
integrations. We can take for $\mathscr T$ all integral words through
length $k<2\ell$ with entries at most $2L+1$, including $e$. Then
$t\le2^k$ and $\kappa\ll\log^2(2\ell)$ by \eqref{eq:den}.
Proposition~\ref{prop:dimension}(i) yields, with an absolute $c_0>0$,
\[
 D_E(J)+2^{2\ell-J-1}+3
       \ge c_0\sqrt\eta\,2^{\ell/2}/\log(2\ell).
\]
Choose $\ell=\lfloor\frac23(J-\log_2\log(2J)-C_\eta)\rfloor$.
The ratio $2^{2\ell-J-1}/2^{\ell/2}$ is at most
$2^{-C_\eta-1}/\log(2J)$. Taking $C_\eta$ sufficiently large, the last
two terms on the left absorb at most half the right hand side for large
$J$. Now $2^{\ell/2}\gg_\eta 2^{J/3}/(\log(2J))^{1/3}$, as required.
\end{proof}

\section{Nonvanishing in sets of odd weights}\label{sec:support}

The passage from a sum of weight spaces to a single weight requires
some information on the zero sets of the $z_j$. We prove two estimates.
For every $\varepsilon>0$, the first gives a finite set of odd weights
whose nonvanishing members generate all sufficiently large integers
outside a set of primes of upper relative density less than $\varepsilon$.
The second controls the number of summands
needed in such representations.

\subsection{Translations of rational functions}
For $u\ge2$ assign mass $1$ to each $(2v+1)/(2u)$, $0\le v<u$, and
mass $-u$ to $1/2$, adding masses at coincident points. Write $c_{u,b}$
for the resulting coefficients and set
\[
 f_u(X)=\sum_b\frac{c_{u,b}}{X+b},\qquad
 S_{u,a}(X)=\sum_{\nu=1}^a f_u(X-\nu),\qquad
 H_{u,a}(T)=S_{u,a}(a-T).
\]
For $0\le t<p$ put
\[
 W_u(t)=-\sum_{b<t/p}c_{u,b},\qquad
 Z_{u,a,j}=\sum_{t\ne-a}W_u(t)(t+a)^{-j}\quad\text{in }\F_p ,
\]
where the summation is over $\F_p$ and $W_u$ is read on the indicated
representatives. If $p>2u\max(1,a)$, the pole $-a$ is outside the
support. Translation gives
\begin{equation}\label{eq:translation}
 Z_{u,a,j}-Z_{u,0,j}=[T^{j-1}]H_{u,a}(T)\quad(j\ge1).
\end{equation}
Indeed the lower end of each interval $pb<t<p$ loses the terms at
$\lfloor pb\rfloor+1+\nu$, $0\le\nu<a$, whereas the upper ends cancel
because the total mass is zero. The first of the lost arguments is
congruent to the fractional part of $-pb$ modulo $p$, and multiplication
by $-p$ modulo $1$ permutes the fractions with their masses. This
gives the sign and the denominators in \eqref{eq:translation}.

By symmetry $W_u(-t)=-W_u(t)$, so the even moments at $a=0$ vanish.
For odd $3\le j<p-1$ one has
\begin{equation}\label{eq:moment}
 Z_{u,0,j}=-(2^j-1)(u^j-u)z_{j,p}.
\end{equation}
In fact, putting $n=p-j$, summation of $t^{n-1}$ on the intervals
gives $\sum_b c_{u,b} B_n(b)/n$ modulo $p$, by the same permutation.
The multiplication formula
$\sum_{v=0}^{m-1}B_n(v/m)=m^{1-n}B_n$ follows by summing the
generating functions. Subtracting the even numerators at denominator
$2u$ and the mass at $1/2$ gives
$(2^{1-n}-1)(u^{1-n}-u)B_n/n$, proving \eqref{eq:moment}.

We shall use the following elementary observation about shifts. For
$X=(X_1,\ldots,X_b)$ put $K_0=\C(X_1,\ldots,X_b)$ and let $\sigma_i$
translate $X_i$ by $1$. Suppose commuting semilinear maps on rows of
length $s+t$ are given by
\[
 (U,L)\longmapsto(\sigma_i U+(\sigma_i L)G_i,\ \sigma_i L),
 \qquad G_i\in\operatorname{Mat}_{t\times s}(K_0).
\]
\begin{lemma}\label{lem:shift}
Suppose the $t$ entries of $A$ are linearly independent over $\C$.
If for each $0\ne v\in\C^s$ some entry of $G_1v$ is not a rational
difference $\sigma_1 b-b$ in $K_0$, then the translates of $(0,A)$
by nonnegative shifts of total size less than $s+t$ span $K_0^{s+t}$.
\end{lemma}
\begin{proof}
Once the increasing sequence of spans stabilises, each map carries
the resulting space onto itself by invertibility. Its projection onto
the last $t$ coordinates is invariant under the ordinary shifts.
The reduced row echelon matrix of such a space is fixed by all shifts,
so is constant. Indeed a rational function periodic in one variable
has no finite pole in that variable and hence is constant in it.
The projection is therefore full by the independence of the entries
of $A$. The annihilator projects injectively onto the first $s$
coordinates, and by the triangular form its image is invariant under
ordinary shifts. If nonzero, it contains a nonzero constant vector $v$
with a unique lift $(v,b)^t$ in the annihilator. Pairing with the
transformed rows gives $\sigma_i b-b=G_i v$, a contradiction.
Thus the dimension increases at every step until it is $s+t$.
\end{proof}

For a rational difference, the sum of the coefficients of
$(X_1-\alpha)^{-j}$ over any orbit $\alpha+\Z$ of poles is zero
for each $j>0$, by telescoping the partial fractions. This will give
the hypothesis of Lemma~\ref{lem:shift} in both applications.

We record two further calculations common to the estimates. At
$a\in[1,m]$ the expression
\begin{equation}\label{eq:polar}
 [T^{h-1}]\frac{(a-T)^e}{t+a-T}
 =\sum_{i=0}^{h-1}(-1)^i\binom ei a^{e-i}(t+a)^{i-h}
\end{equation}
is the principal part of $(-t)^e/(t+a)^h$ at $t=-a$, with terms
$i>e$ understood to be zero. The polynomial part at infinity is
\begin{equation}\label{eq:poly}
 (-1)^e\sum_{v=0}^{e-h}\binom{-h}v a^v t^{e-h-v}.
\end{equation}
After summing against any functions of $t$ indexed by the rows, for
$0\le e\le M$, this polynomial part has rank at most $M+1$ as a
matrix with columns $(a,h)$. Grouping by $h+v$ separates each group
into a row factor and a column factor.

For the denominator estimates let $M=Rm$ with $R\ge1$ an integer.
We take $J,R$ fixed as $m$ tends to infinity. Consider products of
binomial polynomials $\binom{a_i-\theta_i T}{e_i}$ with $\sum e_i\le M$,
where $1\le a_i\le m$ and the $\theta_i$ are algebraic integers of
absolute value $1$ at every embedding. For primes $q>m/J$ we can
clear the coefficients by the part of $M!$ supported on those primes.
Its logarithm is at most $M\log(RJ)+o(M)$, by partial summation
in the prime number theorem. More generally, for fixed $c$ with
$cJ>1$,
\begin{equation}\label{eq:largeprimes}
 \sum_{m/J<q\le cm}\frac1q=\frac{\log(cJ)+o(1)}{\log m}
 \qquad(q\ \text{prime}).
\end{equation}
For $q\le m/J$ put $e_q=\lfloor\log(CM)/\log q\rfloor$ with fixed
$C\ge1$. The coefficient of degree $v$ in such a product has
denominator at $q$ dividing $q^{v e_q}$. This follows from
Vandermonde's identity and
\[
 \binom{-\theta T}{i}=(-1)^i\frac{\theta T}{i}
             \prod_{j=1}^{i-1}\left(1+\frac{\theta T}{j}\right)
 \quad(i\ge1).
\]
In particular $\prod_{q\le m/J}q^{2Je_q}$ has logarithm at most
$2m+o(m)$, since the prime powers of exponent at least two contribute
$o(m)$ for fixed parameters. At each embedding the sum of absolute
coefficients of one binomial polynomial is bounded by
$\binom{m+e_i}{e_i}\le2^{m+e_i}$, by taking absolute values in the
product defining it.

\subsection{Weights outside a given congruence class}
\begin{proposition}\label{prop:grid}
For any odd prime $q$,
\[
 \lim_{J\to\infty}\dens\{p:z_{j,p}=0\text{ for all odd }3\le j\le J
                                       \text{ with }q\nmid j\}=0 .
\]
\end{proposition}

\begin{proof}
Put $\omega=\exp(2\pi\mathrm i/q)$ and $K=\Q(\omega)$.
Take a sufficiently large integer $d$, and set
\[
 R=d^3,\quad Q=dR,\quad J=100Q^2,\quad M=Rm,\quad
 P=\binom{M+2}2,\quad N=dP .
\]
We shall bound the upper relative density at this $J$ by
$O(\log(2d)/d)$. Only $m$ tends to infinity during the rank comparison.
For $2\le u\le d+1$, $B=(B_1,B_2)\in[1,m]^2\cap\Z^2$, define
\[
 T_{u,B}(X)=S_{u,B_1}(X_1)-\omega S_{u,B_2}(X_2),\qquad
 Q_\alpha(X)=\binom{X_1}{\alpha_1}\binom{X_2}{\alpha_2}.
\]
Consider the matrix with $N$ rows $(u,\alpha)$, $|\alpha|\le M$,
columns $(B,h)$, $1\le h\le J$, and entries
\begin{equation}\label{eq:grid}
 [T^{h-1}](Q_\alpha T_{u,B})(B-T(1,\omega)).
\end{equation}

We first prove that the rows are independent over $\C$. A relation
would give polynomials $Q_u$ of degree at most $M$, indexed by the
nonzero ones $u\in I$. Write $Q_u=\sum_{j=1}^t b_{uj} A_j$ in a
basis of their span over $\C$. For $a\in\Z_{\ge0}^2$ write
\[
 G_{u,a}(X)=T_{u,B+a}(X+a)-T_{u,B}(X)
 =\sum_{\nu=0}^{a_1-1}f_u(X_1+\nu)
       -\omega\sum_{\nu=0}^{a_2-1}f_u(X_2+\nu).
\]
The rows
\[
 \big((Q_u(X+a)G_{u,a}(X))_{u\in I},\ (A_j(X+a))_{1\le j\le t}\big)
\]
are the translates in Lemma~\ref{lem:shift} with
$(G_i)_{ju}=b_{uj}G_{u,e_i}$ for the unit shifts $e_i$.
The two transformations commute by the displayed formula. In any
nontrivial constant combination of the $f_u$, the largest $u$ occurring
has a pole at $-1/(2u)$ with nonzero residue and no other pole in its
integer orbit. Since every row of $(b_{uj})$ is nonzero, the lemma
applies with $s=\#I$.

Choose an invertible square of these translates with $|a|<s+t$ and
clear denominators by products of the linear pole factors. Its
determinant is a nonzero polynomial $D(X)$ of degree at most
$2dM+O_d(1)$. At $X=B-T(1,\omega)$, for $B\in[1,m-2d]^2\cap\Z^2$,
multiply the square by the column with first $s$ entries $1$ and last
entries $\sum_{u\in I} b_{uj} T_{u,B}(X)$. Each entry of the product
vanishes modulo $T^J$ by the proposed relation at $B+a$. All poles
are off the integer sites. Multiplication by the adjugate gives
\begin{equation}\label{eq:gridzero}
 D(B-T(1,\omega))=O(T^J).
\end{equation}

Here is the plane intersection argument excluding \eqref{eq:gridzero}.
Write $m'=m-2d$, let $b=\lfloor m'/4\rfloor$ and $k=16Q$.
For large $m$ we have $\deg D\le3Qm'$. Consider all translates by
$[0,b]^2\cap\Z^2$ of the directional derivatives of $D$ of orders
$0,\ldots,k-1$ in direction $(1,\omega)$. They have no common
irreducible curve. Indeed, if such a curve were everywhere tangent
to this direction, its irreducible equation would divide its directional
derivative, hence that derivative would vanish. The curve would be a
parallel line. Its $(b+1)^2$ translates are distinct since $\omega$
is irrational, contradicting the degree bound. Otherwise each translated
curve occurs in $D$ with multiplicity at least $k$, by differentiation
at a general transverse point. There are at least $b+1$ distinct
translates along one of the axes. Invariance under a nonzero integer
translation forces a curve to contain the whole line through each of
its points in that direction, by polynomial continuation from integer
multiples, and this cannot hold in both coordinate directions. But
$k(b+1)>\deg D$.

Choose two linear combinations without common factor, taking first a
nonzero member and then avoiding its finitely many irreducible factors.
At every site in $[1,m'-b]^2\cap\Z^2$ the local intersection multiplicity
is at least $J-k$, since substitution along the line in \eqref{eq:gridzero}
maps the local quotient onto $\C[T]/(T^{J-k})$. The first coordinate
already generates the parameter. The plane B\'ezout inequality would
give $(m'-b)^2(J-k)\le(3Qm')^2$, contrary to $J=100Q^2$. This proves
the claimed rank.

Now let $p>\max(M,J+1)$ belong to the exceptional set of the proposition.
Work at any prime ideal above $p$. By \eqref{eq:translation}, the
coefficients of $T_{u,B}(B-T(1,\omega))$ are
\[
 Z_{u,B_1,j}-\omega^j Z_{u,B_2,j}-(1-\omega^j)Z_{u,0,j},
 \qquad 1\le j\le J .
\]
For $j\ge2$ the last term vanishes by parity, \eqref{eq:moment}, or
$q\mid j$. For $j=1$ its contribution after multiplication by $Q_\alpha$
has rank at most $P$, since for fixed $\alpha$ the rows are proportional.
For the remaining terms change to monomials in $X_1,X_2$. Fix one
direction and the exponent of the other variable. Multiplication by
the latter power, rescaling $T$ by a unit and repeating the columns
over the other sites are common linear operations on the columns.
In one variable we have to bound the rank of
\[
 [T^{h-1}](a-T)^e\sum_{j=1}^J Z_{u,a,j}T^{j-1}.
\]
By \eqref{eq:polar} this is the sum against $W_u(t)$ of a principal
part. The full rational function gives a matrix of rank at most $p$
by factoring through $t$, and \eqref{eq:poly} contributes at most
$M+1$. The pole is outside the support since $p>2(d+1)m$.
Thus \eqref{eq:grid} has rank at most
\begin{equation}\label{eq:gridrank}
 P+2(M+1)(p+M+1).
\end{equation}
For $p\le x=dM/32$ this is less than $N/3$ for large $d$ and then
large $m$.

It remains to clear the denominators with a bound uniform in $d$.
At each site multiply the entire series modulo $T^J$ by the product
of the factors
\[
 V-2u\theta T,\quad \theta\in\{1,\omega\},\quad 2\le u\le d+1,
 \quad 1\le V\le2um,
\]
where $V$ runs over the integers divisible by a prime greater than $m/J$.
This is a triangular transformation of the columns with nonzero diagonal
in characteristic zero. The summands of $H_{u,a}(\theta T)$, including
those from $1/2$, each have a single denominator of the displayed
linear form. Whenever $V$ has a large prime factor this denominator
cancels before coefficient extraction. By \eqref{eq:largeprimes} the
number of selected $V$ for each $u$ is at most
$2um(\log(2uJ)+o(1))/\log m$. Each factor has coefficient norm at most
$2u(m+1)$ at each embedding. The logarithm of the product norm is
therefore $O(d^2m\log(2d))+o_d(m)$. This is where the choice $R=d^3$
is convenient.

For $q_1\le m/J$, the denominator of $[T^v]H_{u,a}(\theta T)$ at
$q_1$ divides $q_1^{(v+1)e_{q_1}}$, since $CM\ge2(d+1)m$. Thus the
scalar for small primes described after
\eqref{eq:largeprimes}, together with the indicated part of $M!$ for
the binomial polynomials, clears all entries. Before clearing, the
coefficients of $H_{u,a}(\theta T)$ through degree $J-1$ have logarithmic
size $O_d(\log(2m))$ since $J$ is fixed. The binomial norm bound and
$\log(RJ)\ll\log(2d)$ now give a
bound $O(M\log(2d))+o_d(M)$ for the logarithm of the absolute value of
each integral entry at every embedding. The leading constant is absolute.

Choose a nonzero determinant $\mathfrak d$ of order $N$ after clearing.
Its norm has logarithm at most
$[K:\Q](O(NM\log(2d))+o_d(NM))$, including the determinant expansion.
At every unramified exceptional prime in the indicated interval,
\eqref{eq:gridrank} and row elimination over each local ring give
$v_{\mathfrak p}(\mathfrak d)\ge 2N/3$ for every $\mathfrak p\mid p$.
Since $\sum_{\mathfrak p\mid p} f_{\mathfrak p}=[K:\Q]=q-1$, we have
\[
 v_p(N_{K/\Q}\mathfrak d)
  =\sum_{\mathfrak p\mid p}f_{\mathfrak p}v_{\mathfrak p}(\mathfrak d)
  \ge (q-1)\,2N/3 .
\]
Comparing the bounds and including the primes up
to $M$ proves the asserted $O(\log(2d)/d)$ estimate by
\eqref{eq:primeweight}. The successive cutoffs $x=dRm/32$ have ratio
tending to one, so the estimate holds for the full upper limit.
Monotonicity in $J$ completes the proof.
\end{proof}

\subsection{An interval of odd weights}
\begin{proposition}\label{prop:window}
For every sufficiently large integer $J$ one has
\begin{equation}\label{eq:window}
 \dens\{p:z_{j,p}=0\text{ for every odd } j\in[J/1200,J]\}
                  \ll \frac{\log(2J)}{J}.
\end{equation}
\end{proposition}
\begin{proof}
Use $u=2$, so the masses at $1/4,1/2,3/4$ are $1,-2,1$.
Suppress $u$ in $f,S_a,H_a,W,Z_{a,j}$ for this proof. Let
$D_X^{[i]}$ denote extraction of the coefficient of $y^i$ after
replacing $X$ by $X+y$. Set
\[
 d=\lfloor J/1200\rfloor,\quad M=512m,\quad B=1024d,\quad N=d(M+1).
\]
Use rows $(\ell,e)$ with $\ell=2d+2,2d+4,\ldots,4d$ and $0\le e\le M$,
and columns $(a,h)$ with $1\le a\le m$ and $0\le h<B$. The entries are
\begin{equation}\label{eq:onevar}
 [T^h]\binom{a-T}e D_T^{[\ell]}(T H_a(T)).
\end{equation}
We prove full row rank over $\Q$ by the one-variable form of
Lemma~\ref{lem:shift}. Suppose there is a relation and write its
polynomials in the binomial basis as $Q_\ell=\sum_{j=1}^t b_{\ell j}A_j$,
where $A_1,\ldots,A_t$ are a basis of their span, $1\le t\le d$.
At $X=a-T$ the differentiated factor is
$T D_X^{[\ell]}S_a-D_X^{[\ell-1]}S_a$ since $\ell$ is even.
Use the shift matrix with two columns
\[
 G_{j1}=\sum_\ell b_{\ell j}D_X^{[\ell]} f,\qquad
 G_{j2}=-\sum_\ell b_{\ell j}D_X^{[\ell-1]} f .
\]
At $-1/4$ all derivative orders shown have distinct pole orders, and
no other pole belongs to this integer orbit. Thus a constant linear
combination of the columns which is a rational difference in every
entry has both coefficients zero. By Lemma~\ref{lem:shift} the first
$t+2$ translates of $(0,0,A)$ are independent.

Clearing the fixed pole factors gives a nonzero determinant of degree
at most $(t+2)M+O_J(1)$. At each $1\le a\le m-t-1$ multiply the matrix
of translates at $X=a-T$ by the column whose first entries are $T,1$
and whose other entries are
\[
 \sum_\ell b_{\ell j}
       \big(T D_X^{[\ell]}S_a-D_X^{[\ell-1]}S_a\big).
\]
Since $S_{a+1}(X+1)=S_a(X)+f(X)$, the translate of order $v$
gives the proposed relation at $a+v$ modulo $T^B$. The adjugate shows
that the determinant vanishes to order $B$ at every such $a$.
This contradicts $B>512(d+2)$ for large $m$.

Let $p>\max(M,J+1)$ belong to the set in \eqref{eq:window}. Put
$W_\ell(t)=-\sum_{v\ne t}W(v)(v-t)^{-\ell}$ in $\F_p$. Then
\begin{equation}\label{eq:interpolation}
 \sum_{t\ne-a}\frac{W_\ell(t)}{(t+a)^j}
     =\binom{j+\ell}{\ell}Z_{a,j+\ell}\quad(1\le j<B),
 \qquad W_\ell(-a)=-Z_{a,\ell}.
\end{equation}
Indeed interpolate $(X+a)^{p-1-j}$ at the points $t\in\F_p$ using
$1-(X-t)^{p-1}$ and take $D_X^{[\ell]}$ at $X=v$. The term $t=v$
is zero, $\binom{p-1}{\ell}=1$ in $\F_p$, and the differentiated
polynomial has value $\binom{j+\ell}{\ell}(v+a)^{-j-\ell}$ off
$-a$ and zero there. Summation against $W(v)$ proves the first
identity. The second follows from the definition.
For $0\le j<B$, \eqref{eq:translation} gives
\[
 [T^j] D_T^{[\ell]}(T H_a(T))=\binom{j+\ell}{\ell}Z_{a,j+\ell},
\]
because $J/1200\le\ell+j\le J$ and the moments at zero vanish by
parity or the assumption on $p$.

Change from binomial polynomials to monomials. For $h\ge1$ the matrix
with entries $\sum_{t\ne-a} W_\ell(t)(-t)^e/(t+a)^h$ has rank at most
$p$. Its principal part gives the terms with $j>0$ in \eqref{eq:onevar}
by \eqref{eq:polar} and \eqref{eq:interpolation}. Subtract the
polynomial part \eqref{eq:poly} summed over \emph{all} $t$, of rank
at most $M+1$. The correction left at $t=-a$ is
\[
 -W_\ell(-a)(-1)^h\binom eh a^{e-h},
\]
taken as zero for $h>e$. Indeed the value of the polynomial part there
is the coefficient of $(t+a)^h$ in $(-t)^e$. This gives precisely
the missing term $j=0$. The $h=0$ columns contribute at most $m$,
so the total rank is at most $p+M+1+m$.

To control denominators let $k=\lfloor d/64\rfloor$,
$b=\lceil m/k\rceil$, $a_0=b\lfloor a/b\rfloor$. Replace $H_a$ in
\eqref{eq:onevar} by $H_{a-a_0}$. The change has rank at most
\begin{equation}\label{eq:cut}
 2\{k(M+1)+3m(4d+1)\}
\end{equation}
in both characteristics. In fact at $X=a-T$ the removed function
is $S_{a_0}(X)$. Take partial fractions of $X^eD_X^{[i]}S_{a_0}(X)$
for $i=\ell,\ell-1$, treating the external factor $T$ separately.
For each of at most $k$ nonzero choices of $a_0$ the polynomial parts
use the $M+1$ powers of $X$ through degree $M$. For each pole
$\nu-c$, $1\le\nu\le m$, $c=1/4,1/2,3/4$, the coefficients of its
principal part are independent of $a_0$ once $\nu\le a_0$.
Thus for each order through $4d+1$ a single column function,
including the indicator of $\nu\le a_0$, suffices. This proves
\eqref{eq:cut} after substitution and coefficient extraction.

The ratio of \eqref{eq:cut} to $N$ is less than $0.09$ for large $d$
and then large $m$, since $2(1/64+12/512)<0.09$. We may therefore
choose a nonzero minor of order $\lfloor0.9N\rfloor$, whereas the
rank at the specified primes up to $N/4$ is less than $0.4N$.
The coefficients through degree $B-1$ of $D_T^{[\ell]}(T H_{a-a_0}(T))$
now have denominators dividing
$\operatorname{lcm}(1,\ldots,4b)^{J+1}$, of logarithm $O(m)+o_J(m)$
since $J/k$ is bounded. The binomial polynomials require a further
$O(m\log(2J))+o_J(m)$ in the logarithm by \eqref{eq:largeprimes}
and the small-prime estimate there. The norm of the raw binomial
polynomial is at most $2^{m+M}$, and the derivatives of fixed order
contribute $O_J(\log(2m))$ to the logarithm. The resulting integer
minor has logarithmic size $O(Nm\log(2J))+o_J(m^2)$ and valuation at
least $0.49N$ at each of the indicated primes. Summing and including
the primes up to $M$ gives \eqref{eq:window} by \eqref{eq:primeweight},
since $M/N\ll1/J$ and the successive cutoffs $N/4$ have ratio
tending to one.
\end{proof}

\section{Fixed weights and indecomposables}\label{sec:weights}

\subsection{Multiplication on a set of primes}
The two rings $\mathcal A$ and $\mathcal D_E$ are reduced, since raising
a sequence to a positive power preserves its support. A class in
$\mathcal D_E$ is a unit if its zero set has upper relative density
zero, by taking inverses at all nonzero coordinates. We need a
finite-dimensional consequence of this observation.

\begin{lemma}\label{lem:cover}
Let $V\subset\mathcal D_E$ be finite-dimensional and let $f_1,\ldots,f_b$
be classes whose supports together cover $E$ up to a set of upper
relative density zero. Some rational linear combination of the $f_i$
acts injectively on $V$ by multiplication.
\end{lemma}
\begin{proof}
Choose representatives and write $E_i$ for their supports. Discard
sets of upper relative density zero and denote by $V_i$ the image of
$V$ in $\mathcal D_{E_i}$. The matrix of multiplication by
$\sum_j x_j f_j$ from $V_i$ into $\sum_j f_j V_i$ has a maximal column
minor which is a nonzero polynomial in the $x_j$, since multiplication
by $f_i$ is injective there. Use the minor $1$ if $V_i=0$. The product
of the finitely many polynomials is nonzero, so we may choose a rational
point at which every minor is nonzero. Any element in the kernel
then restricts to zero on all the $E_i$ and hence is zero on $E$.
\end{proof}

\begin{lemma}\label{lem:gcd}
For every $\varepsilon>0$ there is a finite set $\mathcal J$ of odd
integers at least $3$ such that, outside a set of primes of upper
relative density less than $\varepsilon$,
\[
 \gcd\{j\in\mathcal J:z_{j,p}\ne0\}=1 .
\]
There is an integer $H$ depending only on $\mathcal J$ such that at
each of these primes every $s\ge H$ is a sum, with repetitions allowed,
of weights in the displayed set.
\end{lemma}
\begin{proof}
Apply Proposition~\ref{prop:grid} with $q=3$ to obtain, outside an
exceptional set of upper relative density less than $\varepsilon/2$,
an odd $a\le J_0$ with $z_{a,p}\ne0$. For each odd prime $q\le J_0$
apply it again, with the sum of the finitely many exceptional bounds
less than $\varepsilon/2$. Let $J_1\ge J_0$ dominate the resulting
cutoffs and take all odd weights between $3$ and $J_1$. Each prime
divisor of $a$ fails to divide at least one weight with nonzero
coordinate. This proves the gcd assertion by finite subadditivity.

Modulo $a$ the additive semigroup generated by these weights is a
subgroup, by finiteness, and is the whole group by the gcd assertion.
A shortest sum for a residue uses at most $a-1$ terms, since its
successive partial sums, including zero, are distinct modulo $a$.
Its weight is at most $(a-1)J_1$. Adding copies of $a$ proves the
claim with $H=J_0J_1$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:weight}]
Take $0<\varepsilon<\eta=\dens(E)$ in Lemma~\ref{lem:gcd}.
On removing the exceptional primes we obtain $E'\subset E$ with
$\dens(E')\ge\eta-\varepsilon>0$. For $0\le v\le w-H$ the finitely
many monomials in the $z_j$, $j\in\mathcal J$, of weight $w-v$ have
supports covering $E'$. By Lemma~\ref{lem:cover} a rational combination
of them acts injectively on $Z_v^{\mathcal D}(E')$. Its image lies in
$Z_w^{\mathcal D}(E')$ by \eqref{eq:double} and the stuffle product.
Consequently
\[
 \dim Z_w^{\mathcal D}(E)\ge\dim Z_w^{\mathcal D}(E')
 \ge\max_{0\le v\le w-H}\dim Z_v^{\mathcal D}(E')
 \ge\frac{D_{E'}(w-H)}{w-H+1}.
\]
The cumulative bound now gives the claim, since $H$ is fixed. Restriction
from $\mathcal A$ can only decrease dimension.
\end{proof}

\subsection{Products and Zhao indices}
\begin{proof}[Proof of Corollary~\ref{cor:products}]
Write $b=2^{1/3}$, $h_j=\dim Z_j^{\mathcal D}(E)$ and $q_j=q_j(E)$.
Choose homogeneous lifts of a basis of the space of indecomposables
in every positive degree. They generate $R(E)$ by induction on degree,
since each product in the definition of $q_j$ has factors of smaller
degree. Comparison with the polynomial algebra on these lifts gives
the coefficientwise inequality
\begin{equation}\label{eq:hilbert}
 \sum_{j\ge0}h_j T^j\ \preccurlyeq\ \prod_{j\ge1}(1-T^j)^{-q_j}.
\end{equation}
If $\limsup q_j^{1/j}<b$, we could choose $b^{-1}<z<1$ with
$z\limsup q_j^{1/j}<1$. Then $\sum q_j z^j$ and hence the product
would converge at $z$, contrary to Theorem~\ref{thm:weight}.

For the assertion in each large weight fix $w$ and put
$D=\lfloor0.74\log(2w)\rfloor$. If $f_j$ is the dimension of the
span of the permitted generators of weight $j$, the same polynomial
algebra comparison gives
\[
 \dim V_w\le z^{-w}\exp\left(\frac{1}{1-z}
                             \sum_{j=1}^w f_jz^j\right)\quad(0<z<1).
\]
There are $\binom{j-1}{r-1}$ indices of depth $r$ at weight $j$.
Counting both conventions and both ranges of depth gives
\[
 \sum_{j=1}^w f_j z^j\le
 4\sum_{r=1}^{D+1}\sum_{j\ge r}\binom{j-1}{r-1}z^j
 =4\sum_{r=1}^{D+1}\left(\frac z{1-z}\right)^r .
\]
Take $z=79371/100000$. Then $2z^3>1$ and
$0.74\log(z/(1-z))<1$, the latter following for example by truncating
the series for $\exp(50/37)$ after degree $11$. Thus
$\dim V_w\le z^{-w}\exp(o(w))$. Moreover $\mathcal B_w\subset V_w$
for large $w$ by \eqref{eq:double}. For the two further ranges defining
$L_w$ the binomial bound $\binom wr\le 2^{w h(r/w)}$ gives
$\dim L_w\le4(w+1)2^{w h(1/25)}$, where $h(1/25)<1/3$. Subtracting
these upper bounds from Theorem~\ref{thm:weight} proves the fixed-weight
claim in (i). The assertion about finite alphabets is proved together
with Theorem~\ref{thm:alphabet} in Section~\ref{sec:alphabet}.

For (ii) we use Seki's spanning theorem \cite[Theorem~A]{SekiBasis}.
Reversing the indices to pass from increasing to decreasing variables
gives precisely the family $(1,2,\bu)$ with $\bu$ composed of $2$'s
and $3$'s. In particular $q_j\le h_j\le d_{j-3}\ll(3/2)^j$ for $j\ge3$,
by the recurrence for $d_j$, and $h_1=h_2=0$. Set $t=b^{-1}$ and
$S(J)=\sum_{j=0}^J h_j$. The first bound of Theorem~\ref{thm:weight}
gives $S(J)\ge D_E(J)\gg_E b^J/(\log(2J))^{4/3}$. Hence
\[
 \sum_{j=0}^J h_jt^j
  =t^J S(J)+(1-t)\sum_{j=0}^{J-1}t^j S(j)
  \gg_E J/(\log(2J))^{4/3},
\]
using just $J/2\le j<J$. The product in \eqref{eq:hilbert} truncated
at $j=J$ dominates the left side at $T=t$. Its logarithm is
$\sum_{j=1}^J q_j t^j+O(1)$, since the remaining terms are bounded by
$(1-t)^{-1}\sum_{j\ge1}q_j t^{2j}$ and $(3/2)t^2<1$. Taking logarithms
proves the claimed inequality. If $jq_jt^j\le c<1$ eventually, the sum
would be at most $c\log J+O(1)$, proving the assertion on the upper limit.

Finally put $N=w-3$. The index $\bu$ of length $k$ has $N-2k$ threes
and $3k-N$ twos. For $x=k/N\in[1/3,1/2]$ there are at most $2^{NF(x)}$
possibilities, where
\[
 F(x)=x\log_2 x-(1-2x)\log_2(1-2x)-(3x-1)\log_2(3x-1)
\]
with $0\log_2 0=0$. Indeed the count is $\binom k{N-2k}$. The function
is strictly concave since
$(\log 2)F''(x)=1/x-4/(1-2x)-9/(3x-1)<0$. We have $F(2/5)=2/5$,
and $F(a/1000)<1/3$ for $a=372,454$, as follows by the integer
inequalities
\[
 a^{3a}<2^{1000}(1000-2a)^{3(1000-2a)}(3a-1000)^{3(3a-1000)} .
\]
Thus outside the specified interval the total count is at most
$(N+1)2^{\theta N}$ for a fixed $\theta<1/3$. In the first quotient
of (ii) apply (i), and in the quotient by all products use the
infinitely many $w$ with $q_w\ge b^w/(2w)$. In each case the discarded
indices contribute negligibly. The maximum of the dimensions at the
remaining depths is at least the dimension left divided by $N+1$.
\end{proof}

\section{Fixed and growing depths}\label{sec:depth}

\subsection{An estimate for the depth filtration}
Put $D_E(J,R)=\dim\sum_{v=0}^J F_R Z_v(E)$, including the empty
index. The usefulness of \eqref{eq:ord} for this quantity comes from
the identity $\dep(i^\vee)=c(i)+1$. For a pair of nonempty words
the merged index in \eqref{eq:data} has $c(i)+c(j)+1$ letters $X$.
Hence its star value belongs to $F_{c(i)+c(j)+2} Z_{|i|+|j|}(E)$
by \eqref{eq:dual} and \eqref{eq:filtration}.

\begin{lemma}\label{lem:depth}
Let $2\le D\le\ell/4$, $R\ge D$, and set
\[
 n=\sum_{a=0}^D\binom\ell a,\qquad
 t=\begin{cases}\displaystyle\sum_{a=0}^{2D-R}\binom{2\ell}a& (R<2D),\\
 0&(R\ge2D).\end{cases}
\]
Then, with an absolute implied constant,
\begin{equation}\label{eq:depth}
 D_E(2\ell,R)+t+3\gg
 \sqrt{\frac{\eta n}{\min\{2\ell,\,2D\sum_{j=1}^{2\ell}1/j\}}}.
\end{equation}
\end{lemma}
\begin{proof}
Take $e$ and the words ending in $Y$ of length at most $\ell$ with
$c(i)\le g=D-1$. The number with exactly $a$ letters $X$ is
$\sum_{j=a+1}^\ell\binom{j-1}a=\binom\ell{a+1}$. Thus the total is
$n$, with at least $n/2$ having $c(i)=g$ by the successive binomial
ratios. In the star system retain $h$ and the entries $C_{ij}$ with
$c(i)+c(j)+2\le R$. All retained parameters lie in the required sum
by duality. An omitted entry starts with at least $R-1$ occurrences of
$X$ on the two sides. By \eqref{eq:initial}, each subsequent $dx$
uses one further $X$, so the integral word contains at most
$2g+1-R=2D-R-1$ letters $X$. If $R<2D$ we may take the suffix-closed
set of all such words through length $2\ell$, including $e$, of size
$t$. Otherwise every parameter is retained. All integral words in the
system have length at most $2\ell$ and contain at most $2g+1$ letters
$X$, so their entries are at most $2D$. Apply
Proposition~\ref{prop:dimension}(ii) with the two denominators
preceding it.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
Set $\ell=\lfloor J/2\rfloor$, $D=g+1$ and $R=r$. Then
$n\asymp_g\ell^{g+1}$ and $t=O_g(\ell^{\max(2g+2-r,0)})$.
For $r>3(g+1)/2$ the exponent in this error is strictly less than
$(g+1)/2$. This proves the first cumulative estimate by \eqref{eq:depth}.

At the endpoint $g=2a-1$, $r=3a$ we restrict the words on which
the omitted parameters can contribute. Put
\[
 L=\lfloor\ell/(2a)\rfloor,\qquad
 B=\left\lfloor\frac{\delta L}{(\log(2\ell))^{1/a}}\right\rfloor
\]
with a small positive $\delta$ to be chosen. Use all suffixes of
\[
 Y^{u_1}X Y^{u_2} X\cdots X Y^{u_{2a}},\qquad
 1\le u_i\le B\ (i\le a),\qquad 1\le u_i<L\ (i>a).
\]
For large $\ell$ the lengths are at most $2a(L-1)+2a-1\le\ell$.
The number with $g$ letters $X$ is $\asymp_a B^a L^a$ and the number
with fewer is $O_a(B^{a-1}L^a)$. Indeed after deleting $d\ge1$
separators the remaining runs have the bounds of the last $2a-d$
runs, with the first allowed to have length zero.

Retain the same parameters as in Lemma~\ref{lem:depth}. For an omitted
entry the initial total number of $X$'s is at least $3a-1$. Suppose
the two final words have $g-d_1$ and $g-d_2$ such letters. The two
prefixes added to the initial words use together at most
$a-1-d_1-d_2$ further $X$'s. On side $i$ these prefixes can meet at
most $a-d_i$ runs of $Y$, starting at run $d_i+1$ of the original
word. All are bounded by $B$. Thus every integral word required for
an omission has at most $a-1$ occurrences of $X$ and length at most
$2aB+a+1\le 2\max_{i\in\mathscr W}|i|\le 2\ell$, allowing for the
initial differential $dy$. A suffix-closed set of $O_a(B^a)$ words
suffices. Proposition~\ref{prop:dimension}(ii) and \eqref{eq:den} give
\[
 D_E(J,3a)+O_a(B^a)+3
      \gg_a \sqrt\eta\,(BL)^{a/2}/\sqrt{\log(2\ell)}.
\]
The constants are independent of $\delta$, since the fraction of
distinguished rows eventually exceeds $1/2$. The error is
$O_a(\delta^a L^a/\log(2\ell))$ and the right hand side is
$\gg_a\sqrt\eta\,\delta^{a/2}L^a/\log(2\ell)$. Choosing $\delta$
small in terms of $a,\eta$ proves the second cumulative estimate.

For $v>(r-1)^2$ each index of weight $v$ and depth less than $r$
has an entry at least $r$. Lemma~\ref{lem:insert} then gives
$F_r Z_v(E)=Z_{v,r}(E)$. Removing the finitely many smaller weights
and taking the largest dimension among the remaining weights through
$J$ loses at most a factor $J$. The bounds tend to infinity, so the
selected weights $v$ are unbounded. Replacing $J$ by $v\le J$ in
the resulting increasing lower bounds proves both assertions.
\end{proof}

\subsection{Uniformity in the depth}
The following consequence of the two nonvanishing estimates controls
the depth added by multiplication.

\begin{lemma}\label{lem:dyadic}
There are absolute constants $C_1,\gamma>0$ such that for every
sufficiently large $w$ there exists $E_w\subset E$ of upper relative
density at least $\eta/2$ with the following property. For each
$p\in E_w$ and every integer $w/2\le N\le w$ one can write
$N=j_1+\cdots+j_s$ with odd $j_i\ge3$, where
\[
 s\le C_1\log(2w),\qquad j_1\ge\gamma w,\qquad
 z_{j_1,p}\cdots z_{j_s,p}\ne0 .
\]
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:gcd} with error below $\eta/4$ and let $H$ be
its bound for representations. By Proposition~\ref{prop:window}
the sum of the exceptional bounds over $J=2^k$ starting at a
sufficiently large $2^{k_0}$ is below $\eta/4$. Remove from $E$ the
first exceptional set and those for $2^{k_0}\le 2^k\le w$. This is
a finite union for each $w$, giving the claimed density. We can also
discard $p\le w+1$.

While the remainder $N'$ is at least $H_0=2\max(H,2^{k_0})$, choose
the largest power of two $J\le N'/2$ and subtract an odd $j$ in
$[J/1200,J]$ with $z_{j,p}\ne0$. The new remainder lies between
$N'/2$ and $(1-1/4800)N'$. In particular the first subtracted weight
exceeds $w/9600$. The last remainder lies in $[H_0/2,H_0)$ and has
a representation with a bounded number of terms by Lemma~\ref{lem:gcd}.
The geometric decrease requires $O(\log(2w))$ steps with an absolute
constant. For sufficiently large $w$ depending on $E$ the fixed last
number of terms is at most $\log(2w)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:growing}]
Put $\ell=\lfloor w/4\rfloor$, $S=\lceil C_1\log(2w)\rceil$ and
$R=r-2S$. Choose $C$ large enough that $R\ge r/2$ in the asserted
range. For each $0\le v\le2\ell$, the products of weight $w-v$
in Lemma~\ref{lem:dyadic} form a finite family whose supports cover
$E_w$. By Lemma~\ref{lem:cover} a linear combination acts injectively
on $F_R Z_v(E_w)$. Express each factor $z_j$ as the value at
$(j-1,1)$ divided by $j$, using \eqref{eq:double} in the desired
convention, and express the input in that convention by
\eqref{eq:filtration}. Every term of the stuffle product has depth at
most $R+2S=r$ and contains an entry at least $\gamma w-1$, since
mergers can only increase the exponent. Take $c<\gamma/2$. Then
Lemma~\ref{lem:insert} puts the entire image in $Z^\circ_{w,r}(E_w)$.
Taking the largest input space gives
\begin{equation}\label{eq:maximum}
 \dim Z^\circ_{w,r}(E)\ge \frac{D_{E_w}(2\ell,R)}{2\ell+1}.
\end{equation}

First take $D=\lfloor R/2\rfloor$ in Lemma~\ref{lem:depth}, so $t=0$.
Decreasing $c$ if necessary gives $D\le\ell/4$. As
$n\ge\binom\ell D\ge(\ell/D)^D$, the logarithm of the right hand side
of \eqref{eq:maximum} is at least
\[
 \frac D2\log(\ell/D)-O_E(\log(2w)).
\]
Here $D\gg r$ and $\log(\ell/D)\gg\log(ew/r)$. The error is
uniformly negligible since $r\log(ew/r)$ is increasing for $r<w$
and already has order $(\log w)^2$ at the lower endpoint. The upper
bound follows from $\binom{w-1}{r-1}\le(ew/r)^r$.

Suppose next that $r/\log(2w)\to\infty$ and $r/w\to0$. For fixed
$0<\delta<1/12$ take $D=\lfloor(2/3-\delta)R\rfloor$. Then $R\sim r$
and $\ell/R\to\infty$. With $u=2D-R$, the bound
$t\le(u+1)(2e\ell/u)^u$ gives
\[
 \log(t+3)\le u\log(\ell/R)+O_\delta(R),\qquad
 \tfrac12\log(n/\ell)\ge\tfrac D2\log(\ell/R)-O(\log(2w)).
\]
Since $D/2-u\ge3\delta R/2$, we have $t+3=o(\sqrt{n/\ell})$.
Combining \eqref{eq:depth} and \eqref{eq:maximum} and letting $\delta$
decrease to zero gives the factor $1/3$. Finally \eqref{eq:dual} is a
bijection up to sign on the two star families at depths $r$ and
$w+1-r$, giving the reflected assertions.
\end{proof}

\section{Finite alphabets at prescribed depth proportions}\label{sec:alphabet}

For a binary word $v$ put $e_\rho(v)=\#Y(v)-\rho|v|$. The length of
a run of $Y$'s can exceed by one the length of the corresponding run
of entries equal to $1$, since the first $Y$ may end an entry greater
than $1$. We shall impose bounds on both binary runs by bounding
$e_\rho$ on all suffixes. This condition also controls the number of
integrals required for the omitted entries of $C$.

\begin{lemma}\label{lem:band}
Fix $0<\rho<1$ and $0<\delta<1/12$, and write $h=h(\rho)$.
There exist integers $A_0,D_0$ depending only on $\rho,\delta$ with
the following property. For either convention and all sufficiently
large $J$ there are $v,r$ with
\[
 (1/3-3\delta)J\le v\le J,\qquad |r-\rho v|\le D_0,\qquad
 \dim U^\circ_{v,r}(A_0;E)\ge 2^{(h/3-3h\delta)J}.
\]
\end{lemma}

\begin{proof}
Take $\ell=\lfloor(2/3-\delta)J\rfloor$, $k=2\ell-J-1$, and choose
a large fixed integer $B$ in terms of $\rho,\delta$. Put $D=B+1$.
Use $e$ and the words ending in $Y$ of length at most $\ell$ such
that $|e_\rho(v)|\le D$ for every suffix $v$. This is a suffix-closed
set. Subtracting the bounds at the two ends of a constant-letter run
shows that its length is at most $2D/\min(\rho,1-\rho)$.

Let $n_j$ be the number of retained words of length $j$, and
$n=\sum_{j\le\ell} n_j$. We have
\begin{equation}\label{eq:bandcount}
 n_\ell\gg_{\rho,B} 2^{(h-h\delta)\ell},\qquad
 n_\ell/n\gg_{\rho,B}1 .
\end{equation}
For the first bound read from the right in blocks of $B$, prescribing
$\lfloor\rho Bi\rfloor-\lfloor\rho B(i-1)\rfloor$ letters $Y$ in
block $i$ and requiring the first letter read to be $Y$. At block
ends the absolute error is less than one, and inside a block it is
at most $D$. For both possible counts $u=\lfloor\rho B\rfloor$,
$\lceil\rho B\rceil$, Stirling's formula gives
$\binom Bu\ge2^{(h-h\delta)B}$ for large $B$. The first letter costs
only a factor $u/B$ in the first block. An incomplete final block
can be filled by keeping the error within $1$. For the second bound,
any nonempty permissible word can be extended on the left by reducing
the absolute error while it exceeds $1$. Once it is at most $1$ either
letter is allowed for the next step. Thus in
$\lceil D/\min(\rho,1-\rho)\rceil+3$ steps every word has at least
two extensions. At a fixed length these extensions are disjoint for
distinct words. The counts are nondecreasing and at least double in
this fixed number of steps, proving the bound on their sum.

Retain all parameters of weight at most $J$. By \eqref{eq:data}
their depths differ from $\rho$ times the weight by at most $D_0=2D+1$.
The merger adds two entries, producing an entry at least two which
separates the two possible runs of ones. Thus a fixed
$A_0=2\lceil 2D/\min(\rho,1-\rho)+1\rceil$ bounds both the entries
and the runs of ones. Take $d$ to be the dimension of the sum of
the corresponding $U^\circ_{v,r}(A_0;E)$ through weight $J$, including
the empty index.

For a contribution from an omitted $C_{ij}$ the integral word has
length at most $k$. Its innermost letter is $Y$, and the operation
in \eqref{eq:initial} adds either $X$ or $Y$ to one of the two words.
Each subsequent integral letter adds precisely that letter on one
side. At every intermediate stage the two words are suffixes of
the two final words. Thus on any suffix of the integral word the
deviation $e_\rho$ is a sum of two differences of deviations, up to
an error of at most one for the innermost letter. We may take
$\mathscr T$ to consist of $e$ and all words ending in $Y$ through
length $k<2\ell$ satisfying the suffix bound $4D+1$. At length $j$
there are $O_{\rho,B}(2^{hj})$ possibilities, since for $u=\rho j+O_B(1)$
\[
 \binom ju\le \rho^{-u}(1-\rho)^{-(j-u)}\ll_{\rho,B}2^{hj}.
\]
In particular $t\ll_{\rho,B}2^{hk}$. The suffix condition bounds
the entries of the auxiliary integrals in terms of $\rho,B$, and the
same holds for all other integrals by the run bound following
\eqref{eq:initial}.

Apply Proposition~\ref{prop:dimension}(i) with \eqref{eq:den} and
\eqref{eq:bandcount}, using Lemma~\ref{lem:starnegative} for the star
convention. We obtain
\[
 d+t+3\gg_{\rho,B}\sqrt{\eta n/\log(2\ell)} .
\]
The exponential rate on the right in base two is at least
$\frac12 h(1-\delta)(2/3-\delta)>h(1/3-2\delta)$, whereas
$k\le(1/3-2\delta)J$. Hence $d\ge2^{(h/3-2h\delta)J}$ for large $J$.
The binomial estimate just used bounds the sum of the dimensions below
weight $(1/3-3\delta)J$ by $O_{\rho,B}(2^{h(1/3-3\delta)J})$.
Taking the largest of the remaining $O_{\rho,B}(J)$ dimensions
proves the lemma.
\end{proof}

The following evaluation provides factors with bounded entries even
when the odd weights used in Lemma~\ref{lem:gcd} are large. We give
the calculation in our order of summation.

\begin{lemma}[Hessami Pilehrood, Hessami Pilehrood and Tauraso
{\cite[Theorem~4.2]{HPT}}]\label{lem:twos}
For $a\ge1$ and $j=2a+1$,
\begin{equation}\label{eq:twos}
 \zeta_{\mathcal A}^\star(\{2\}^a,1)
 =(-1)^{a+1}\zeta_{\mathcal A}(\{2\}^a,1)
 =4a(1-2^{-2a})z_j ,
\end{equation}
where $\{2\}^a$ consists of $a$ entries equal to $2$.
\end{lemma}
\begin{proof}
Set $c_{N,k}=\binom Nk/\binom{N+k}k$ for $1\le k\le N$, and zero
for $k>N$. The identity \cite[Theorem~2.3, (25)]{HPT}
\[
 H_N^\star(\{2\}^a,1)=2\sum_{k=1}^N\frac{c_{N,k}}{k^{2a+1}}
\]
follows by taking first differences in $N$. Indeed
$c_{N,k}-c_{N-1,k}=k^2 c_{N,k}/N^2$, which gives the recursion for
$a\ge1$. For $a=0$ use $2\sum k c_{N,k}=N$, obtained by telescoping
$2k c_{N,k}=(N+k)c_{N,k}-(N+k+1)c_{N,k+1}$.

Take $p>j+1$ and write $H_k=H_k(1)$ in this calculation. Expanding
$\prod_{i=1}^k(p-i)/(p+i-1)$ in the local rationals gives
\[
 c_{p-1,k}=\frac{(-1)^k k}{p}
       \left(1-p(2H_{k-1}+1/k)+O(p^2)\right).
\]
With $T=\sum_{k=1}^{p-1}(-1)^k/k^{2a}$ and
$S=\sum_{k=1}^{p-1}(-1)^k/k^j$, reflection gives
$T\equiv-T-2apS\pmod {p^2}$. Also $H_{p-1-k}\equiv H_k\pmod p$,
so the summands $(-1)^k(2H_{k-1}+1/k)/k^{2a}$ cancel in reflected
pairs modulo $p$. The star sum is therefore $-2aS$ modulo $p$.
The vanishing of the full power sum and the Bernoulli polynomial
difference formula give
\[
 S\equiv 2^{1-j}\sum_{k=1}^{(p-1)/2}k^{-j}
 \equiv 2^{1-j}\frac{B_{p-j}(1/2)-B_{p-j}}{p-j}
 \equiv -2(1-2^{1-j})z_{j,p}\pmod p .
\]

For the strict sign use noncommuting variables $Y_i$ and the product
$\prod_{n=p-1}^{1}(1+\sum_{i\ge1}Y_i/n^i)$ in descending order.
Its coefficient at an index is the strict sum, and the inverse has
coefficient $(-1)^r$ times the star sum at the reversed index of
depth $r$. In their product take the coefficient of $(1,\{2\}^a)$.
Every interior split has a nonempty suffix consisting of twos, whose
star sum vanishes by scaling the complete symmetric polynomial in the
inverse squares of all nonzero residues. Thus
$h_p(1,\{2\}^a)+(-1)^{a+1}h_p^\star(\{2\}^a,1)=0$.
Reversal at odd weight finishes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:alphabet}]
Choose $0<\delta<\min(1/12,\epsilon/10)$. By Lemma~\ref{lem:gcd}
with exceptional bound less than $\dens(E)/2$, there is a subset
$E'\subset E$ of positive upper relative density on which the set of
weights in $\mathcal J$ with nonzero coordinate is fixed and has gcd
one. Indeed there are only finitely many subsets of $\mathcal J$.
These weights generate $\Z/m_0\Z$ additively. For each residue $b$
choose a shortest sum representing $b$. It uses at most $m_0-1$
terms by distinctness of partial sums modulo $m_0$, including zero.
Let $s_b$ be its weight and $P_b$ the corresponding monomial in the
$z_j$, using the empty product for $b=0$. Each $P_b$ is a unit on
$E'$. For all $E$ with $\dens(E)\ge\eta_0>0$ we may use the same
$\mathcal J$, taking the exceptional bound less than $\eta_0/2$.
Consequently $H=(m_0-1)\max\mathcal J$ is a common upper bound
for the $s_b$ in all these applications.

Apply Lemma~\ref{lem:band} on $E'$ with $J=W-H$, obtaining $v',r'$.
Take $b\equiv a_0-v'\pmod{m_0}$, put $v=v'+s_b$ and multiply the
selected space by $P_b$. By \eqref{eq:twos} each factor may be written
in the chosen convention with entries at most two and just one entry
equal to one. In a stuffle with such a factor the largest entry increases
by at most two and the longest run of ones by at most one. Indeed
a merger produces an entry at least two, and the entries from the old
index in any resulting run are consecutive ones in that index. Thus
we may take
\[
 A=A_0+2(m_0-1).
\]
The depth lies between $r'$ and $r'+s_b$, so every resulting depth
differs from $\lfloor\rho v\rfloor$ by at most $D_0+H+1$.
We can therefore take $\mathcal I=[-D_0-H-1,D_0+H+1]\cap\Z$.
The map is injective on $E'$, whence at least one of these depths has
dimension at least $2^{(h/3-3h\delta)(W-H)}/(2D_0+2H+3)$, with
$h=h(\rho)$. This is at least $2^{(h/3-\epsilon)W}$ for large $W$.
Also $(1/3-\epsilon)W\le v\le W$ and $v\equiv a_0\pmod{m_0}$.
Restriction from $E$ to $E'$ gives the same lower bound on $E$.
Finally $\dim\mathcal B_v$ is at most the number of partitions of $v$.
Evaluating the partition generating function at $x=\exp(-1/\sqrt v)$
bounds this number by
\[
 x^{-v}\prod_{j\ge1}(1-x^j)^{-1}
 =\exp\left(\sqrt v+\sum_{d\ge1}\frac1{d(e^{d/\sqrt v}-1)}\right)
 \le\exp\left(\sqrt v\left(1+\sum_{d\ge1}d^{-2}\right)\right).
\]
Since $3h\delta<\epsilon$, subtracting this bound from the estimate
before rounding the exponent still gives $2^{(h/3-\epsilon)W}$ for
large $W$. One of the finitely many displacements occurs for infinitely
many of these weights, which also gives the assertion about
$\mathcal B_v$ in Corollary~\ref{cor:products}(i).
\end{proof}

\section*{Acknowledgements}
The author used Codex 6.3 Astra and Gemini Neon to assist with the
research, to search for related literature, to check the correctness of
the proofs and to polish and revise the exposition of the manuscript.

\clearpage
\pdfbookmark[1]{References}{bib}
\bibliographystyle{amsplain}
\bibliography{references}

@misc{Bachmann,
  author        = {H. Bachmann},
  title         = {There are infinitely many non-{Wolstenholme} and non-{Wieferich} primes},
  howpublished  = {Preprint},
  year          = {2026},
  note          = {arXiv:2612.09531v1},
  eprint        = {2612.09531v1},
  primaryClass  = {math.NT},
  url           = {https://arxiv.org/abs/2612.09531v1},
  archivePrefix = {arXiv}
}

@misc{BachmannHoffman,
  author        = {H. Bachmann},
  title         = {A {Hoffman} basis for finite and symmetric multiple zeta values},
  howpublished  = {Author's note},
  year          = {2026},
  note          = {14 November},
  url           = {https://www.henrikbachmann.com/uploads/7/7/6/3/77634444/bachmann_hoffmanbasisforfinitesymmzv_v2.pdf}
}

@article{BallRivoal,
  author        = {K. Ball and T. Rivoal},
  title         = {Irrationalit{\'e} d'une infinit{\'e} de valeurs de la fonction z{\^e}ta aux entiers impairs},
  journal       = {Invent. Math.},
  volume        = {146},
  number        = {1},
  year          = {2001},
  pages         = {193--207},
  doi           = {10.1007/s002220100168},
  url           = {https://doi.org/10.1007/s002220100168}
}

@article{Brown,
  author        = {F. Brown},
  title         = {Mixed {Tate} motives over {$\mathbb{Z}$}},
  journal       = {Ann. of Math. (2)},
  volume        = {175},
  number        = {2},
  year          = {2012},
  pages         = {949--976},
  doi           = {10.4007/annals.2012.175.2.10},
  eprint        = {1102.1312},
  archivePrefix = {arXiv},
  url           = {https://doi.org/10.4007/annals.2012.175.2.10}
}

@article{Chen,
  author        = {K.-T. Chen},
  title         = {Iterated path integrals},
  journal       = {Bull. Amer. Math. Soc.},
  volume        = {83},
  number        = {5},
  year          = {1977},
  pages         = {831--879},
  doi           = {10.1090/S0002-9904-1977-14320-6},
  url           = {https://doi.org/10.1090/S0002-9904-1977-14320-6}
}

@article{DeligneGoncharov,
  author        = {P. Deligne and A. B. Goncharov},
  title         = {Groupes fondamentaux motiviques de {Tate} mixte},
  journal       = {Ann. Sci. {\'E}cole Norm. Sup. (4)},
  volume        = {38},
  number        = {1},
  year          = {2005},
  pages         = {1--56},
  doi           = {10.1016/j.ansens.2004.11.001},
  eprint        = {math/0302267},
  archivePrefix = {arXiv},
  url           = {https://doi.org/10.1016/j.ansens.2004.11.001}
}

@article{Fischler,
  author        = {S. Fischler},
  title         = {Linear independence of odd zeta values using {Siegel}'s lemma},
  journal       = {J. Lond. Math. Soc. (2)},
  volume        = {113},
  number        = {4},
  year          = {2026},
  pages         = {Paper No. e70535},
  doi           = {10.1112/jlms.70535},
  eprint        = {2109.10136},
  archivePrefix = {arXiv},
  url           = {https://doi.org/10.1112/jlms.70535}
}

@article{HPT,
  author        = {Kh. {Hessami Pilehrood} and T. {Hessami Pilehrood} and R. Tauraso},
  title         = {New properties of multiple harmonic sums modulo {$p$} and {$p$}-analogues of {Leshchiner}'s series},
  journal       = {Trans. Amer. Math. Soc.},
  volume        = {366},
  number        = {6},
  year          = {2014},
  pages         = {3131--3159},
  doi           = {10.1090/S0002-9947-2013-05980-6},
  eprint        = {1206.0407},
  archivePrefix = {arXiv},
  url           = {https://doi.org/10.1090/S0002-9947-2013-05980-6}
}

@article{Hoffman,
  author        = {M. E. Hoffman},
  title         = {Quasi-symmetric functions and mod {$p$} multiple harmonic sums},
  journal       = {Kyushu J. Math.},
  volume        = {69},
  number        = {2},
  year          = {2015},
  pages         = {345--366},
  doi           = {10.2206/kyushujm.69.345},
  eprint        = {math/0401319},
  archivePrefix = {arXiv},
  url           = {https://doi.org/10.2206/kyushujm.69.345}
}

@article{Hoffman1997,
  author        = {M. E. Hoffman},
  title         = {The algebra of multiple harmonic series},
  journal       = {J. Algebra},
  volume        = {194},
  number        = {2},
  year          = {1997},
  pages         = {477--495},
  doi           = {10.1006/jabr.1997.7127},
  url           = {https://doi.org/10.1006/jabr.1997.7127}
}

@article{IKZ,
  author        = {K. Ihara and M. Kaneko and D. Zagier},
  title         = {Derivation and double shuffle relations for multiple zeta values},
  journal       = {Compos. Math.},
  volume        = {142},
  number        = {2},
  year          = {2006},
  pages         = {307--338},
  doi           = {10.1112/S0010437X0500182X},
  url           = {https://doi.org/10.1112/S0010437X0500182X}
}

@unpublished{KZ,
  author        = {M. Kaneko and D. Zagier},
  title         = {Finite multiple zeta values},
  note          = {To appear in the proceedings of the 17th {MSJ-SI} conference on {Modular Forms and Multiple Zeta Values}, Adv. Stud. Pure Math.},
  url           = {https://www2.math.kyushu-u.ac.jp/~mkaneko/papers/FMZV.pdf}
}

@article{Kaneko2019,
  author        = {M. Kaneko},
  title         = {An introduction to classical and finite multiple zeta values},
  journal       = {Publ. Math. Besan{\c{c}}on Alg{\`e}bre Th{\'e}orie Nombres},
  number        = {1},
  year          = {2019},
  pages         = {103--129},
  doi           = {10.5802/pmb.31},
  url           = {https://doi.org/10.5802/pmb.31},
  volume        = {2019}
}

@misc{Luo2026,
  author        = {J. Luo},
  title         = {Nonvanishing and linear independence of finite zeta values at odd weights},
  howpublished  = {Preprint},
  year          = {2026},
  note          = {https://hexagonmath.org/2612.09039v1},
  url           = {https://hexagonmath.org/2612.09039v1}
}

@misc{Matsusaka,
  author        = {T. Matsusaka},
  title         = {One of the numbers {$Z_{\mathcal{A}}(3)$} and {$Z_{\mathcal{A}}(5)$} is non-zero},
  howpublished  = {Preprint},
  year          = {2026},
  note          = {arXiv:2611.36287v1},
  eprint        = {2611.36287v1},
  primaryClass  = {math.NT},
  url           = {https://arxiv.org/abs/2611.36287v1},
  archivePrefix = {arXiv}
}

@misc{Ogarko,
  author        = {V. Ogarko},
  title         = {More than one quarter of primes are non-{Wolstenholme}},
  howpublished  = {Preprint},
  year          = {2026},
  note          = {arXiv:2612.34727v1},
  eprint        = {2612.34727v1},
  primaryClass  = {math.NT},
  url           = {https://arxiv.org/abs/2612.34727v1},
  archivePrefix = {arXiv}
}

@article{Rivoal2000,
  author        = {T. Rivoal},
  title         = {La fonction z{\^e}ta de {Riemann} prend une infinit{\'e} de valeurs irrationnelles aux entiers impairs},
  journal       = {C. R. Acad. Sci. Paris S{\'e}r. I Math.},
  volume        = {331},
  number        = {4},
  year          = {2000},
  pages         = {267--270},
  doi           = {10.1016/S0764-4442(00)01624-4},
  eprint        = {math/0008051},
  archivePrefix = {arXiv},
  url           = {https://doi.org/10.1016/S0764-4442(00)01624-4}
}

@article{SaitoWakabayashi,
  author        = {S. Saito and N. Wakabayashi},
  title         = {Sum formula for finite multiple zeta values},
  journal       = {J. Math. Soc. Japan},
  volume        = {67},
  number        = {3},
  year          = {2015},
  pages         = {1069--1076},
  doi           = {10.2969/jmsj/06731069},
  eprint        = {1305.6529},
  archivePrefix = {arXiv},
  url           = {https://doi.org/10.2969/jmsj/06731069}
}

@article{SakugawaSeki,
  author        = {K. Sakugawa and S. Seki},
  title         = {On functional equations of finite multiple polylogarithms},
  journal       = {J. Algebra},
  volume        = {469},
  year          = {2017},
  pages         = {323--357},
  doi           = {10.1016/j.jalgebra.2016.07.035},
  eprint        = {1509.07653},
  archivePrefix = {arXiv},
  url           = {https://doi.org/10.1016/j.jalgebra.2016.07.035}
}

@article{Seki,
  author        = {S. Seki},
  title         = {Regular primes, non-{Wieferich} primes, and finite multiple zeta values of level {$N$}},
  journal       = {Integers},
  volume        = {24},
  year          = {2024},
  pages         = {Paper No. A22},
  doi           = {10.5281/zenodo.10680412},
  eprint        = {2310.06809},
  archivePrefix = {arXiv},
  url           = {https://doi.org/10.5281/zenodo.10680412}
}

@misc{SekiBasis,
  author        = {S. Seki},
  title         = {On {Zhao}'s conjectural basis for finite multiple zeta values},
  howpublished  = {Preprint},
  year          = {2026},
  note          = {arXiv:2611.18536v1},
  eprint        = {2611.18536v1},
  primaryClass  = {math.NT},
  url           = {https://arxiv.org/abs/2611.18536v1},
  archivePrefix = {arXiv}
}

@article{Terasoma,
  author        = {T. Terasoma},
  title         = {Mixed {Tate} motives and multiple zeta values},
  journal       = {Invent. Math.},
  volume        = {149},
  number        = {2},
  year          = {2002},
  pages         = {339--369},
  doi           = {10.1007/s002220200218},
  eprint        = {math/0104231},
  archivePrefix = {arXiv},
  url           = {https://doi.org/10.1007/s002220200218}
}

@article{Yasuda,
  author        = {S. Yasuda},
  title         = {Finite real multiple zeta values generate the whole space {$Z$}},
  journal       = {Int. J. Number Theory},
  volume        = {12},
  number        = {3},
  year          = {2016},
  pages         = {787--812},
  doi           = {10.1142/S1793042116500512},
  eprint        = {1403.1134},
  archivePrefix = {arXiv},
  url           = {https://doi.org/10.1142/S1793042116500512}
}

@incollection{Zagier,
  author        = {D. Zagier},
  title         = {Values of zeta functions and their applications},
  editor        = {A. Joseph and F. Mignot and F. Murat and B. Prum and R. Rentschler},
  booktitle     = {First {European Congress of Mathematics} ({Paris}, 1992), {Vol. II}, {Invited Lectures} ({Part} 2)},
  series        = {Progr. Math.},
  volume        = {120},
  pages         = {497--512},
  publisher     = {Birkh{\"a}user},
  address       = {Basel},
  year          = {1994},
  doi           = {10.1007/978-3-0348-9112-7_23},
  url           = {https://doi.org/10.1007/978-3-0348-9112-7_23}
}

@article{Zhao2008,
  author        = {J. Zhao},
  title         = {{Wolstenholme} type theorem for multiple harmonic sums},
  journal       = {Int. J. Number Theory},
  volume        = {4},
  number        = {1},
  year          = {2008},
  pages         = {73--106},
  doi           = {10.1142/S1793042108001146},
  eprint        = {math/0301252},
  archivePrefix = {arXiv},
  url           = {https://doi.org/10.1142/S1793042108001146}
}

@incollection{Zhao2016,
  author        = {J. Zhao},
  title         = {Finite multiple zeta values and finite {Euler} sums},
  booktitle     = {{Multiple Zeta Functions, Multiple Polylogarithms and Their Special Values}},
  series        = {Ser. Number Theory Appl.},
  volume        = {12},
  chapter       = {8},
  pages         = {237--278},
  publisher     = {World Scientific},
  address       = {Singapore},
  year          = {2016},
  isbn          = {978-981-4689-39-7},
  doi           = {10.1142/9789814689403_0008},
  eprint        = {1507.04917},
  archivePrefix = {arXiv},
  url           = {https://doi.org/10.1142/9789814689403_0008}
}
\bigskip
\noindent\textsc{Junrong Luo}\\
School of Mathematics and Statistics, Wuhan University, Wuhan 430072, China\\
\textit{E-mail address}\quad\href{mailto:junrong_luo@whu.edu.cn}{\texttt{junrong\_luo@whu.edu.cn}}
\end{document}